\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage[margin=26mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\ifXeTeX
  \usepackage{unicode-math}
  \AtBeginDocument{\Umathchardef\setminus=2 0 "2216\relax}
\fi
\usepackage[hidelinks]{hyperref}
\hypersetup{pdflinkmargin=0.25pt}
\hypersetup{
  pdftitle={Tight NIZK-Free Coherent-Quantum Delegatable Anonymous Credentials with Blind Issuance and Private Delegation from Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Tight NIZK-free coherent-quantum delegatable anonymous credentials from plain LWE},
  pdfkeywords={plain LWE, anonymous credentials, delegatable credentials, blind issuance, private delegation, coherent quantum queries, tight reductions}
}
\ifPDFTeX
  \ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
  \ifdefined\pdftrailerid\pdftrailerid{}\fi
  \ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\fi
\ifdefined\XeTeXrevision
  \makeatletter
  \newsavebox{\refbox}
  \def\tightlink#1#2{%
    \leavevmode\begingroup
    \sbox\refbox{#2}%
    \kern-.25pt\@pdfm@mark{ann width \the\dimexpr\wd\refbox+.5pt\relax\space
      height \the\dimexpr\ht\refbox+.25pt\relax\space
      depth \the\dimexpr\dp\refbox+.25pt\relax\space <</Type/Annot/Subtype/Link\Hy@setpdfborder
      \Hy@setpdfhighlight/A<<#1>>>>}%
    \kern.25pt\usebox\refbox\endgroup}
  \def\hyper@link#1#2#3{%
    \begingroup\Hy@pstringdef\Hy@testname{\expandafter\HyperDestNameFilter\expandafter{#2}}%
    \tightlink{/S/GoTo/D(\Hy@testname)}{#3}\endgroup}
  \def\hyper@linkurl#1#2{%
    \begingroup\Hy@pstringdef\Hy@pstringURI{#2}%
    \tightlink{/S/URI/URI(\Hy@pstringURI)}{#1}\endgroup}
  \def\@cite#1#2{[\kern.05em{#1\if@tempswa, #2\fi}\kern.05em]}
  \makeatother
\fi
\newcommand{\bibdoi}[1]{\href{https://doi.org/#1}{\texttt{doi:\detokenize{#1}}}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\title{Tight NIZK-Free Coherent-Quantum Delegatable Anonymous Credentials with Blind Issuance and Private Delegation from Plain LWE}
\author{Qian Peng\thanks{Sole corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2027-01-02; expanded 2027-01-03}

\begin{document}
\maketitle
\begin{abstract}
If a wallet retains the issuer's reply, the issuer can recognize it long after issuance.
Our delegatable anonymous credential system replaces that reply with a fresh receipt.
Blind issuance hides which sessions produced the holdings in common delivery
slots, even after wallet disclosure; private delegation hides the selected
ancestry within a public cover. One trusted reusable setup supports every
polynomial chain depth at modulus \(q=2^{8k+32}=\Theta(n^8)\) without random oracles.
Two local arithmetic tests certify bits and modular sums in nonrecursive order
\(S\to N\to G\to R\). The proofs are noninteractive; ``NIZK-Free'' excludes an
external general-purpose NP-NIZK compiler. Honest correctness, complete tracing
and uniqueness of judged records hold without error.
Issuance, delegation and showing admit coherent quantum forward XOR queries on
fresh private tapes, while corruptions, wallet updates and opening queries are
classical. Six-wise independence covers three reversible accesses to each saved
blind request. A projection bound limits the distinct authenticated outputs
of one call even under adaptive key disclosure. The opener's secret may be exposed for accountability but is
withheld for privacy. For each fixed polynomial workload, reductions using one
single-secret plain decision-LWE input and at most one adversary execution give
advantage factors \(4\) for online accountability, \(15\) for computational joint
privacy and blindness, and \(18\) for their sum, with zero final additive error.
Public tables and showing capacity can grow with history at large polynomial cost.
\end{abstract}

\section*{Introduction}
To delegate an anonymous credential (AC) along any polynomial chain, each holder
must prove authority without naming the parent credential. Hiding identifiers at a showing
can still leave two links exposed. An issuer can look for its reply
in a disclosed wallet. A recipient can match a parent certificate to one seen
elsewhere. Neither test requires an opening.

In our delegatable anonymous credential (DAC) system the recipient retains a
\emph{receipt} certifying the same state under a fresh commitment. Even a distinctive
valid reply stays inside the proof, along with the request and offer.

To delegate, the holder authenticates a \emph{selection} from a common table of
receipts. Both parties check every row and its public references to earlier rows.
The grant reads only fixed-width projections of the rows. It omits the selected index, parent
opening and chain; even direct issuance by a root can be a private alternative.
Privacy fixes the public traffic and cannot hide what follows from known
candidates, a singleton cover, disclosures or authorized tracing.

The showing checks the whole table. The grant never verifies a parent receipt.
This division keeps the nesting of local proofs independent of depth:
\[
 S\longrightarrow N\longrightarrow G\longrightarrow R
 \qquad\text{(showing, receipt, grant, request).}
\]
The terminal endorsement binds a fresh public name. Two arithmetic tests suffice
without an external general-purpose NP-NIZK compiler or a random oracle, classical
or quantum. One trusted common reference string (CRS) fixes the eighth-power LWE
modulus before any depth is chosen. The table travels in the messages. It needs
neither consensus nor a trusted registry, and no secret updater, online opener
or extra CRS.

A coherent query can range over requests or eligible parents. The server answers
by reversible forward XOR on a fresh private tape. Logging the address of a
plus-state query would make its two paths orthogonal in the log. On a uniform
XOR target the correct query acts as the identity, but after logging a Hadamard
test accepts with probability only \(1/2\). Instead each reply masks a distinct
address. Given a later classical submission we can reconstruct one candidate
address per call and test its support without guessing a selected preimage.

Correct marginals alone do not give privacy. Two addresses can return the same
fair bit or opposite fair bits. A phase target and the same Hadamard test
distinguish these laws with certainty. The joint tape law matters especially
in a blind batch. After the issuer forms a reply coherently, completion must
compute the request again and undo that computation: three accesses in all.
For masks selected on their own commitments we condition on the full first
messages but charge only local patterns.

Online accountability tolerates exposure of the opening secret. Joint privacy
withholds it and stops a trace at a protected box. For each fixed polynomial
workload our single-secret plain decision-LWE tests run an adversary at most
once. The advantage factors are 4 for accountability, 15 for computational
joint privacy and blindness, and 18 for a separate bound on their sum, with
zero final additive error.

\paragraph{Classical credentials and delegation.}
Camenisch and Lysyanskaya~\cite{cl01} allow repeated unlinkable presentations without
revisiting the issuer. P-signatures~\cite{bckl08} combine interactive acquisition with
noninteractive proofs of possession. Belenkiy et al.~\cite{dac09} delegate along chains
with randomizable Groth--Sahai proofs at chain-dependent cost. Fuchsbauer~\cite{fuchsbauer11}
obtains noninteractive issuance and delegation from commuting signatures and verifiable
encryption. Universally composable (UC) systems cover multiple issuers and selective
disclosure via unlinkable redactable signatures~\cite{cdhk15} and practical delegation
with attributes via an ideal functionality~\cite{cdd17}. Our experiments are stand-alone.

Other DACs use mercurial signatures~\cite{cl19} or, in a practical construction,
equivalence-class signatures~\cite{msbm23}. Griffy et al.~\cite{glmpks24} use structured parameters
per level to protect mercurial-signature DACs against participating issuers. Our
privacy and blindness bound (\(15\alpha\)) compares eligible senders even for a malicious
recipient, with fixed cover traffic and explicit opening exclusions. It implies no
equivalence to UC or other lineage-privacy definitions.

\paragraph{What the proofs certify.}
Groth~\cite{groth} studies simulation soundness for a group-based language.
Peikert--Shiehian~\cite{ps19} obtain general NP-NIZKs from plain LWE via correlation
intractability, and Waters--Wee--Wu~\cite{www25} give dual-mode NIZKs and hidden-bits
techniques at polynomial modulus-to-noise ratios. Han et al.~\cite{hlwg23} give almost-tight
multi-user signatures from LWE in the standard model. Under adaptive corruption the loss
grows quadratically with the security parameter, independently of user and signature counts.

Zhandry's~\cite{zhandry12} \(2q\)-wise independence principle for simulating random
functions under \(q\) quantum queries gives six-wise independence for our three accesses.
Boneh--Zhandry~\cite{bz13} treat quantum chosen-message security, including Lamport and
Merkle signatures. Blind-unforgeability~\cite{amrs20} concerns quantum authentication,
not issuance blindness. Abdolmaleki et al.~\cite{acemv25} study quantum simulation
soundness with superposition simulator access. Here a bank of one-use openings
authenticates a typed transcript. Its row certificates check credential and bank
arrays (Sections~\ref{sec:circuits} through~\ref{sec:native}), including Boolean policies.

\paragraph{Lattice and post-quantum credentials.}
Libert et al. give lattice signatures with efficient protocols and dynamic group
signatures~\cite{llmnw16}, then zero-knowledge arguments for integer relations at
polynomial modulus~\cite{llnw18}. Our arithmetic uses reusable setup instead of an
interactive Sigma protocol or random oracle. Jeudy--Roux-Langlois--Sanders~\cite{jrs23}
give a lattice signature with efficient AC protocols. Bootle, Lyubashevsky, Nguyen
and Sorniotti (BLNS)~\cite{blns} give a practical random-oracle framework.
Theorem~7.3 of the July~25, 2023 full version of BLNS~\cite{blns}
converts an \(\mathsf{Int\mbox{-}NTRU\mbox{-}ISIS}_f\) adversary into a
\(\mathsf{NTRU\mbox{-}ISIS}_f\) adversary. The leading advantage term in the lower bound
has coefficient \(1/(6Q)\), with separate subtractive terms, where \(Q\) bounds queries
to the interactive preimage oracle \(\mathcal O_{\rm pre}\). Their parameter calculation
uses \(Q=Q_{\rm Issue}\,Q_{H_{\rm ISIS}}\). The \(O(Q)\) loss refers to this component
reduction, not to every credential game or to a count of showings.
Nguyen and Siemer~\cite{ns26} give a tight reduction from the
\(\mathsf{GenISIS}_f\) assumption to its interactive variant
\(\mathsf{IntGenISIS}_f\), not a blanket loss claim for credential games.

Wang et al.~\cite{pcc26} obtain depth-independent presentations via non-uniform
incrementally verifiable computation (NIVC) and define enhanced delegation anonymity
relative to allowed leakage. Their post-quantum instantiation uses FRI recursion and
hash-based signatures in the quantum random oracle model. Here the depth-independent
quantity is the plain-LWE modulus \(q=\Theta(n^8)\) in the standard model. The cover
and showing capacity still grow polynomially with history. Table~\ref{tab:comparison}
distinguishes these costs from advantage loss.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{3.0cm}YYYY@{}}
\toprule
\textbf{Work} & \textbf{Assumption / Model} & \textbf{Delegation \& Privacy} & \textbf{Proof Layer \& Queries} & \textbf{Loss / Depth Scaling} \\
\midrule
Belenkiy et al.~\cite{dac09} & Pairings, CRS & Randomizable DAC chains & Groth--Sahai; classical & Chain-dependent proof size \\
Fuchsbauer~\cite{fuchsbauer11} & Pairings, CRS & Noninteractive issuance and delegation & Commuting signatures; classical & Not compared \\
Camenisch et al.~\cite{cdhk15,cdd17} & UC model & Multi-issuer AC / attribute DAC & Ideal functionalities; classical & UC guarantees \\
Crites--Lysyanskaya~\cite{cl19}; Mir et al.~\cite{msbm23} & Group-based & Mercurial / equivalence-class DAC & Signature randomization; classical & Not compared \\
Griffy et al.~\cite{glmpks24} & Structured parameters & Privacy against participating issuers & Mercurial signatures; classical & Parameters per level \\
Libert et al.~\cite{llmnw16,llnw18}; Jeudy et al.~\cite{jrs23} & Lattices & Signatures, integer relations, AC & Efficient protocols; classical & Not compared \\
BLNS~\cite{blns}; Nguyen--Siemer~\cite{ns26} & Lattices & Practical AC / hints & Random oracle in BLNS & \(O(Q)\) in BLNS Thm.~7.3; tight hints reduction \\
Wang et al.~\cite{pcc26} (PCC) & Hash-based, QROM & Recursive state, EDA & FRI / NIVC recursion; QROM & Depth-indep.\ presentation \\
Prior v1.1.0~\cite{pw27dac11} & Plain LWE, \(q=\widetilde{O}(n^5)\), CRS, std. & Blind issuance, hidden-chain DAC & Internal circuit proof; classical & Constant \((4,17,20)\), 0 add.\ err. \\
\textbf{This work} & Plain LWE, \(q=\Theta(n^8)\), CRS, std. & Blind issuance, hidden-chain DAC, comp.\ blindness (\(15\alpha\)) & Direct arithmetic cert.\ (no ext.\ NP-NIZK compiler); coherent forward XOR & Constant \((4,15,18)\), 0 add.\ err.; depth-indep.\ \(q\) \\
\bottomrule
\end{tabularx}
\caption{What depends on delegation depth: chain proofs, public parameters, presentations or the modulus. Privacy games differ; a component loss does not bound a whole system.}
\label{tab:comparison}
\end{table}

\section{The theorem and the security boundary}\label{sec:theorem}

Ordinary calls still update wallets as in version~1.1.0~\cite{pw27dac11} (January~2,
2027). Quantum calls read an atomic snapshot. Their outputs can enter later ordinary
calls. Participants need not keep the experiment's private logs.

\begin{theorem}[Fresh forward queries]\label{thm:credentials}
Let \(n\ge2\) and let \(L\) be any maximum number of selected grant edges.
For the DAC in Sections~\ref{sec:parameters} through~\ref{sec:presentation} in the
experiments of Section~\ref{sec:games}, put
\[
 k=\max(6,\lceil\log_2 n\rceil),\qquad
 q(n,L)=2^{8k+32}.
\]
For every fixed polynomial workload let \(\alpha\) be the maximum absolute
decision gap of the corresponding finitely specified tests in
Section~\ref{sec:loss}, including both privacy orientations. With one
classical, single-secret decision input per test and at most one forward
execution of an adversary, the finite bounds are
\[
 \begin{aligned}
 \Pr[\mathrm{accountability}]&\le4\alpha,\qquad
 |\Pr_0[1]-\Pr_1[1]|\le15\alpha,\\
 \Pr[\mathrm{accountability}]+|\Pr_0[1]-\Pr_1[1]|&\le18\alpha .
 \end{aligned}
\]
The last bound has its own tests. Correctness, complete tracing and uniqueness
of judged records in real setup have failure probability zero. The constants
charge advantage only. Samples, storage and gates have polynomial overhead.
The same construction supports every polynomial \(L\) without an input \(L\)
at setup.
\end{theorem}

The theorem uses a single trusted reference string, as in the earlier release.
Only the opening authority keeps a setup secret \(v_C\). It may be exposed in
accountability (\(4\alpha\)), whereas the privacy experiment withholds setup and
opening secrets (\(15\alpha\)). The bound of \(15\alpha\) is computational, including
for blindness. Only after the replacements in Section~\ref{sec:middle} do the
two views agree exactly. Protection follows a box into any longer history in
which it appears. After full wallet disclosure the blind comparison concerns
common delivery slots. Direct arithmetic certification still uses noninteractive
proofs on the credential arrays. It requires neither an external general-purpose
NP-NIZK compiler nor a random oracle, classical or quantum. We assume neither
circular security nor security on structured lattices.

\subsection{Conventions}\label{sec:conventions}

\paragraph{Order of choices.}
Fix a pair of algorithms (one for accountability, one for joint privacy),
their auxiliary-input convention and deterministic polynomial clocks, including
the workload and register bounds over all tapes and histories. In the uniform
formulation each algorithm and its input generator is uniform quantum polynomial
time. A selected branch invoking an adversary runs its generator once; its output,
possibly a joint quantum state, is independent of the fresh decision instance and
setup coins and is not copied. Alternatively supply external auxiliary input
under the same independence condition, with the same input law on both sides
of each test. The latter conclusion is relative to that input, not advice-free.

The two clocks determine the requirements on a single publicly computable
integer function \(T=T(n)\) satisfying Section~\ref{sec:budgets} for both algorithms.
Its \emph{value}, not merely its bit length, must be polynomially bounded.
Only after fixing this function do we form the finite menu:
one accountability test, two directed privacy tests and two directed sum tests.
At each \(n\), \(\alpha\) maximizes the absolute differences of output-one
probabilities over these tests, not over algorithms with the same clocks.
Neither the menu nor an orientation is chosen from the sampled instance.
These bounds are not setup inputs. Different calls have independent tapes
except for the specified blind continuation. Only explicitly retained state
survives; there is no archive of tapes or per-show state.

\paragraph{Wire convention.}
Write \(\langle a_1,\ldots,a_j\rangle\) for concatenation of the frames
\(1^{|a_i|}0a_i\) at specified arity. A list of \(m\) entries starts with
\(1^m0\), then one frame per entry, even for fixed-width projections.
A list used as a tuple field is itself framed once. Fixed arrays, in contrast,
are raw concatenations without counts or headers. Traverse matrices by row
then column, tuples and arrays in displayed order and indices increasingly;
use low bits first in fixed-width integers and residues. Literal tags use
eight-bit ASCII in reading order (high bit first), with type letters
\(R,G,N,S\) uppercase and role and message tags lowercase as printed.
Inside a frame the unary representation is \(1^j\). Sets are sorted by bit
string and reject repeats; ordered lists retain their order. A padded string
is one frame followed by zeroes up to capacity. The same bounded scans, inside
and outside proofs, reject overflow, out-of-range values, bad counts or offsets,
nonzero padding, extra bits and invalid references. Failure is not a valid string.

\section{Credential experiments}\label{sec:games}

The four tags denote a request proof \(R\), a grant \(G\) (direct issuance or delegation),
a normalized receipt \(N\) and a showing \(S\). We use the same letter \(R\) for the request
commitment when it denotes a bit string. A profile \(c\) sets the trust and attribute
format. The holder commits to a state \(s\) satisfying an offer \(o\) and sends a request
\(Q\). A sender chooses a root or a parent in a public table \(H\), and replies with \(G\).
The holder creates a row \(N\) with commitment \(D_N\) and keeps its opening \((s,r)\).
A presentation answers a public request \(z\). The last three types have locally openable
records. Their canonical pairs include all clear inputs and the full proof. Eligibility,
verification, storage and trace in the games mean exactly the algorithms in
Sections~\ref{sec:credentials} and~\ref{sec:presentation}.

\begin{center}
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
Notation & Meaning \\
\midrule
\(d\) versus \((d,u)\) & Judged record versus opening evidence; uniqueness concerns \(d\), not the seeds \(u\). \\
\(H(X)\) versus \(H\) & Compression on bits versus a table of certificates and routing vectors. \\
\(D\) versus \(D_N\) & Parameter \(nw\) versus the commitment to the state in row \(N\). \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Common operations}\label{sec:common}

Registration is on demand. Equal public strings do not merge honest indices.
External keys, packets, requests, offers and proofs are arbitrary. An honest
operation can use an index with a valid supplied input or a wallet entry. A
designated index uses its existing matching key; external secrets are checked.
The caller may play either role and interleave requests, replies by any eligible
signer, completions, imports of verified holdings with openings, extensions,
showings and public reads in any order. All explicit checks precede use. For
supplied pending data these include state, qualification, key and seed equations:
\(s,a,Q\) must give an allowed state and satisfy the request commitment, and
\(Q\) must verify. The decision to answer precedes honest signing or proving and
uses exact length formulas, never newly selected bank preimages. Accepting or
answering an adversarial packet requires public verification, not extraction.

Ordinary replies can be visible immediately. Between atomic operations the adversary
may repeatedly corrupt any principal, learning the actual \(X\), public data, all
completed holdings and retained ordinary pending records. It may still call honest
algorithms at exposed indices or use disclosed keys locally. Setup fixes neither a
schedule nor an honest set; trustees are separate. The adversary can remember all
transcripts, obtain both full wallets, become the next holder and collude later.
It sees neither transport metadata nor the work tape of an atomic call.

\subsection{The forward call}\label{sec:forward}

A call has a fixed type and public polynomial register sizes. The caller may
supply a polynomial-size deterministic map from \(d\) address bits \(x\)
to the full command, including public guards. Identity on a fitting register gives arbitrary
superpositions of the command itself. A command can select registered indices,
wallet handles, public or adversarial inputs, contexts and allowed external
secrets. The server alone uses the designated honest capabilities in the
specified operations. The map has no read access to their secret registers.
A profile supplies a unary address allowance for \(R,G,N\), and \(z\)
supplies one for \(S\). The actual capacities include the earlier message
sizes as in Section~\ref{sec:sizes}. Exceeding capacity is a public failure. An address can index a
large common table supplied separately. Profiles can have any polynomial
capacity. The simplest classical call has \(d=0\).

Each atomic proof generation uses a new bank for finishing. It is sampled
once for each possible nonce width \(a\), with the same bank across
addresses of that width. A participant bank and its authorization are
similarly sampled once per registered signing index and possible nonce
width for that call. All lengths are bounded by the public polynomial
format. The tables include unused slots. For an external signing command the server can generate
a participant bank and authorization from separate branch coins and
the supplied secret. It still uses its reserved finish bank. Such a
command has no registered signing index. Local adversarial computations
create no honest log entries. The name of a finish bank
is \(f\). The label in the participant message is
\[
             F=(f,\nu),\qquad
             \nu=r_0\oplus(x\,0^{a-d}),\qquad a=n+\text{address capacity},
\]
with a uniform private \(a\)-bit pad per call and width. The finish payload
also binds the entire label. In each length class the map to the nonce
is injective, with a known inverse for the experiment. At a fixed address
its marginal is the ordinary fresh uniform nonce. Both lengths and capacity
are included in parsing. Reservation ranges depend only on public
register bounds and registered indices. Specifically, for each applicable
index and role reserve a bank of length \(a+h\) for every positive nonce
width \(a\) up to a public polynomial maximum from the padded layouts.
Slots are drawn before evaluating any address, even for an idle command.
No reservation is shared between distinct calls or delivery slots. There is no table of exponentially many bank keys.

The remaining fresh branch coins are separate for each operation and purpose.
Each output bit is an independent sum over \(\mathbb F_2\) of all square-free
monomials of degree at most five in \(x\), including 1, with independent fair
coefficients. This uses at most \((1+d)^5\) bits per bit of tape. For any
at most six different inputs, each one is separated from all the others by
a product of at most five coordinate literals. Evaluation on these points
thus has full row rank. The tapes have exact six-wise independence, sufficient
for three reversible quantum evaluations by Zhandry's \(2q\)-wise independence
principle~\cite{zhandry12}. Fixed
public maxima suffice, with unused tails ignored. Ordinary singletons use
the identical marginal laws.

For a private tape \(r\), the reply function \(A_r\) acts by
\begin{equation}\label{eq:forward}
  |x,y\rangle\ \longmapsto\ |x,y\oplus A_r(x)\rangle .
\end{equation}
The first two bits encode status (0 for idle, 1 for failure, 2 for success;
3 is invalid). The fixed-capacity body is zero for idle or failure. On success
it contains the framed tuple of outputs in the stated order with right zero
padding. Reversible
conditional preparation computes the reply into zero workspace, adds it into
any target, then runs the workspace computation backwards. Classical bit
products into fresh bits, XOR and negation implement these steps reversibly.
Equivalently the service prepares \(2^{-|r|/2}\sum_r|r\rangle\), controls
the circuit by that private register and keeps it inaccessible. Tracing it
out gives exactly the fresh-tape channel, even with a reference. A live
continuation uses the same tape as specified below. There is no copy of
\(x\) or of the reply left by the reversible workspace computation. A caller can interfere different
paths immediately, including paths computing different actions on a phase
target. It cannot call the inverse on the same private tape at will.

Ordinary coherent calls include request generation (also with pending output),
root issue, delegation, completion with holding output, and showing, each with
all of its public checks. A grant command may choose root or extension.
Completion uses supplied pending data. A caller can process the outputs of one
gate reversibly for input to the next. Persistent insertion, corruption,
tracing, opening queries and the final submissions are classical. The
coherent interface makes no branch-dependent write into an exposed wallet.

\subsection{Online accountability}\label{sec:online}

The experiment runs real setup and may disclose even \(v_C\). There are no simulated
or left-or-right replies. A command, a snapshot and the coins determine a table
over all addresses, without anyone reading the query address. For each signing
index the table records every successful honest request signature, grant signature
with its input parent history, and terminal signature. A separate log records each
complete honest typed proof and its finish operation.

At any time the adversary may submit requests, grants with covers, normalized
packets or showings. Public checks and tracing determine which valid objects the
experiment inspects, including requests inside grants. A standalone valid request
has no public opening, but the real proof decoder can read its hidden signature in
this experiment. Interleavings are arbitrary. Play stops at the first win.

A win is any of the following, tested against the history at submission.

\begin{enumerate}
\item An accepting showing cannot be traced and judged, the chain is unauthorized under the
checks of Sections~\ref{sec:credentials} through~\ref{sec:presentation}, or there are two different
judge-accepted record sequences for one showing.
\item For a still unexposed honest key, a request signature \eqref{eq:request} or edge
\eqref{eq:grant} in an accepted object is absent as an exact message/signature pair from the
corresponding log. For an honest extension also count changing its authenticated parent history
relative to its log. Here a history is the sequence of selected canonical \(N\) objects back to
the root with their grant records. Ambient table indices and unused alternatives are not part of
this sequence. For a repeated exact edge pair require a match to some logged history.
\item A fresh valid request, grant or showing is attributed to a still unexposed honest
requester, signer or terminal respectively. Also count any fresh accepting use of an honest
proof's finishing key, including for a different type, even after all participant exposures.
A match of either the reserved name or the complete public bank list counts.
\end{enumerate}

\paragraph{\texorpdfstring{F\kern.045em reshness.}{Freshness.}}
At submission time \(t\), let \(\mathcal O_{<t}\) contain the canonical pairs of
\emph{every} honest proof output before \(t\), across all tags, indices, sessions and
exposures. Let \(x\) here include the type and the entire signed public input. Then
\[
 \mathsf{Fresh}_t(x,\pi)\quad\Longleftrightarrow\quad (x,\pi)\notin\mathcal O_{<t}.
\]
A changed signature on an old statement is fresh only if the resulting
complete pair has never appeared earlier. Neither a new wrapper nor a later corruption
deletes any output. At signature level we likewise compare against the entire prior log
of the relevant signing index.
For a grant the cover data in its statement are the projections. Packaging identical proofs with
different supporting data is handled by the history condition. For a showing the pair includes
\(z\) and the entire presentation. Test every eligible honest index matching a public key. Exact
replays are traceable. A verifier requiring a new session puts a new string in \(z\). A
disclosed index can sign arbitrary new messages, while the other indices remain protected. A new
normalization is legitimate if it proves receipt for the committed state. There is no one-use
condition on a grant.

There is also a counting win. In the cumulative classical submissions, including
the inspected nested objects, the adversary exhibits two distinct complete typed
outputs from the support of a single call. The same test applies to two distinct
participant message/signature authorizations of one invocation at one signing
index. We count actual deterministic entries for the sampled tapes, even if their
addresses had zero amplitude. This strengthens a simple count of calls. For
example, \(s+1\) distinct accepting showings attributed to unexposed honest
terminals after \(s\) showing calls force a fresh attribution or such a pair.
Commands whose use is to be forbidden may be rejected identically by an address
guard. More generally, in the absence of a win assign each distinct
accepted request, grant or showing attributed to a still unexposed
honest index to its earliest supporting call. These calls are distinct,
since otherwise two submitted pairs belong to one support. The same
reasoning applies to required exact authorizations per index. An
ordinary singleton reduces to the original exact log.

To test membership, the server reads \(\nu\) from the typed pair or signed
message, tries each past applicable pad, rejects nonzero padding and recomputes
the unique possible address. Signer, exact bytes and, when needed, selected
history are then available. This works also for a prover-chosen nonce. The
server needs only polynomially many tapes and prior classical snapshots.
Events are monitored without sending secret diagnostic results. One can continue
a shadow experiment ignoring wins and select the first win offline.
The same offline convention applies to all separation witnesses.
After registration a principal's \(X\) is used only for bank
authorization and for disclosure. In particular handles and external commands never use a
bitwise comparison with a designated principal's \(X\).

\subsection{One joint privacy experiment}\label{sec:joint}

One bit \(\beta\) governs the entire run, so a later challenge can concern the very
holding delivered by an earlier one. Advantage is the absolute difference of output-one
probabilities. The adversary has the operations of Section~\ref{sec:common} and the adaptive
challenges below. Each comparison checks both inputs for eligibility, secret matching
where needed, public context, lengths and capacity. If either fails, both worlds return
the same failure. No secret-dependent observable choice of call, address, storage location or table
is implicit. Inputs can be supplied in full or by reference. Repetitions, shared keys and
repeated use of the same candidate in different challenges are allowed.
The challenge-specific rules take precedence over all general handle,
import, corruption and continuation rules. A reference conveys no additional
read permission. In particular an exposed participant's ordinary wallet does
not include a live challenge register.

\paragraph{Request.}
For common \(c,o\) and two allowed states with their signing capabilities, the issuer sees
the first message for choice \(\beta\). The experiment discards local work. This covers individually inspected or aborted
sessions even when a malicious issuer sends nothing back.

\paragraph{Blind issuance with delivery.}
The issuer sees requests by session position but completed credentials by delivery
slot. Two users and two sessions with the identity and swap permutations give the
usual blindness test. The batch may have any polynomial size.

\begin{itemize}
\item Supply fixed delivery slots \(y\), each with a holder, state \(s_y\) and signing
capability, and two bijections \(p_0,p_1\) from session positions to these slots. The profile at
a position must agree with either assigned slot. The adversary, acting as the issuer or its
scheduler, sees the individual requests in position order of its choice. An offer at position
\(\ell\) must admit both assigned states. Send \eqref{eq:request} for \(p_\beta(\ell)\). Fresh
requests are independent even for repeated holders.
\item The adversary can use arbitrary issuer algorithms and keys, schedule positions
concurrently, return arbitrary strings or abort, and use the ordinary and other challenge
interfaces. Its response for a position must pass the public checks for that exact request and
its stated cover. Give it the per-position success mask. No unblinding test depends on the
assignment. Ordinary calls on a challenge message, for example a genuine signing call by a
subsequently corrupted issuer, are allowed.
\item Return completed credentials in \emph{delivery-slot order}, without position labels. For
each slot use one public enlarged cover of that slot's profile containing its two possible
successful covers, fixed from the public transcript before completion. A common per-profile
union of the batch's covers for that profile always works. Completion follows
\eqref{eq:receipt} with the actual grant and its private embedding. Announce \(N_y\) and allow
even \(s_y,r_y\) and the entire resulting wallet to be disclosed. Insert the same slot at the
same holder in either world. The normal successful case delivers all slots.
\item Let \(J\) be the set of successful session positions. Release precisely the delivery slots
\[
             Y=p_0(J)\cap p_1(J).
\]
Both possible positions of a released slot must therefore have succeeded. The issuer
gets the mask even if the intersection is empty. Any actual successful session can be completed. The
comparison discloses the wallets of \emph{all} successful deliveries exactly when
\[
             p_0(J) = p_1(J)
\]
as sets of \emph{delivery slots}, not sets of holder identities. Two distinct slots can belong
to the same holder. For example, if one position of an identity-versus-swap comparison succeeds,
the holder sets could agree while the successful slots are different. Neither labeled output is
then released. Revealing which unmatched slot received a credential would itself distinguish the
assignments. For partial delivery the comparison keeps every common delivery and tests the
transcripts of the remaining positions.
\end{itemize}

The blind challenge is atomic, with a malicious issuer callback. Pending tapes stay
inside the live challenge; wallet writes wait for delivery. The issuer may retain
its view and request registered keys and entire retained wallets during the callback.
In contrast, corruption exposes ordinary pending data saved across calls
(Section~\ref{sec:common}). Their labeled openings would reveal the assignment.
Neither long-term keys nor completed credentials are erased.

An issuer can tag even \emph{valid} replies. Offers, proofs and original covers may
differ by position but sit inside \eqref{eq:receipt}, padded under the common profile
and enlarged cover. Showing challenges can use deliveries immediately. The comparison
hides both the issued values among candidates and the match to a retained credential.

\paragraph{Individual blind issuance with a private result.}
This additional test covers the public output of a single successful session with two
\emph{different} possible secret states. Give a common offer with two eligible inputs as in the
request test. The issuer sees the selected request, chooses any response, and learns the public
success bit. On success return the actual public \(N\) of \eqref{eq:receipt} with a common
public cover, at a position independent of the selected state. Only the challenge retains
the private holding. The adversary may obtain repeated fresh showings or
transfer replies from it, on the exact row in any publicly checked table containing it. Check
the use policy, key match, disclosures and capacity against both candidate states. For an
extension check the offered ceiling against both. These uses are challenge boxes under the same
opening rule. There is no exposure of a secret application output through a trace of such a use.

For unequal holdings this guarantee ends \emph{before disclosure of the distinguishing
result}, including a labeled insertion identifying the receiving account. The distinguisher
may stop and output its bit adaptively before then. All candidate signing keys and unrelated
holdings may be disclosed immediately, but not setup or opening secrets. Full disclosure of
completed wallets belongs to the permutation test, which does not stop on participant
corruption. A wallet's plaintext is never hidden from its reader.

\paragraph{\texorpdfstring{T\kern.045em ransfer.}{Transfer.}}
Give a single verified request and public cover and two eligible ways of answering it by
Section~\ref{sec:reply}. Return the complete grant for choice \(\beta\). The recipient can be
entirely malicious, knows its own request seed, and can normalize, redelegate, corrupt, collude
and show without restrictions on its local computation. Either choice can use any supplied valid
history. If the histories need different tables, their union fixes the cover and the
corresponding indices before the comparison. The
choices may differ in root, immediate signer, prior signers, attributes, depth and even root
versus extension whenever both are eligible. The grant is the entire private-transfer output
from the sender. It changes no sender wallet. Giving the two candidate states, openings and all
participant signing keys, excluding setup and opening secrets in privacy, to the distinguisher is
allowed. The new holder can also call ordinary completion
and later reveal that entire holding.

\paragraph{Showing.}
Supply a single \(z\) and two eligible uses of \eqref{eq:show}. Return the complete presentation
on choice \(\beta\). The tables, capacities actually used within \(b\), profiles admitted by
\(z\), roots, terminal keys, hidden slots and depths can differ. The choices need not share a
cover. No sender, issuer or holder need remain unexposed.

\paragraph{Opening queries.}
Protection attaches to canonical pairs: \(S\) for each challenge showing, \(G\) for each
challenge transfer and \(N\) for each challenge blind delivery, including an individual
public result. The set includes the \(S,G\) replies of the individual private-result
interface. Each insertion precedes any further query. On demand the experiment opens
\emph{every other} verifying box locally, with public failure on bad objects. It refuses
exactly the protected pairs. A table or a new envelope does not change the pair inside it. An ordinary trace can be
computed by the caller from these replies up to a protected step. This is also the rule for a
trace interface supplied directly by the game. Unprotected steps remain queryable separately.
There is no ban on modified proofs, other proofs of the same statement, other uses of a public
key, or traces of fresh showings on the same credential. Requests have no opening algorithm. In
the showing-only experiment no \(G\) or \(N\) is protected, so all nonchallenge showings can be
fully traced.

For instance, compare a sequence of showings from the same blind delivery with a sequence from
other deliveries, or delegates from the same hidden parent with delegates from unrelated
parents. The adversary can select the next pair after inspecting all preceding results. These
are specializations of the same joint gap. One can also answer a blind position by calling the
transfer challenge on its actual \(Q\). This gives a blind holder and a hidden sender on the
very same edge. The response is a complete proof before completion starts. The two tests need no
independent guessing bits.

\paragraph{Coherent left-or-right access.}
All ordinary calls remain available. Request, grant and showing challenges,
including both kinds of eligible use of a saved private result, can be gates
\eqref{eq:forward}. Each address specifies both alternatives, tested on the
same snapshot. The clear input and format at that address are common.
The protected set includes the exact successful challenge outputs at
\emph{all} addresses on the sampled tapes. The nonce inversion test implements
this rule. It applies to the designated \(G,N,S\) outputs, never to \(R\).
As before, corruption can immediately follow a challenge.

There is also a coherent blind batch. At initiation a deterministic map
of \(x\) specifies the slots, capabilities and permutations on a snapshot.
Each position may have its own later public offer map of \(x\), chosen
adaptively. At a valid address both proposed assignments pass the announced
tests. Each position has one request gate, in the issuer's chosen order.
After arbitrary intervening operations the issuer has one completion gate on
\((x,y)\), where \(y\) specifies arbitrary replies, aborts and common public
covers. The completion gate is a forward XOR on this full address
and a separate arbitrary output register. For each position the
validity flag includes common parsing, bijectivity, capacity and both
assignment checks. A failed initial slot or permutation format gives
a common batch failure. Each response is checked against the actual request function at
\(x\), with invalid positions treated as failures. The gate returns the mask
and the common deliveries as above, including their openings. It uses a
separate fresh receipt call per slot on the full completion address. Its
capacities must fit that address. All checks for common covers and capacities
are made for both alternatives. The result is returned to the caller for
possible import. In evaluating the gate, each prior request is computed
once and uncomputed once. There is no other access to the private request
function, apart from the experiment's internal tests explained in the proof.
The issuer can prepare \(y\) coherently from the requests. This convention also
allows a single position with two states, returning just its public result.
The ordinary classical blind games above additionally support mutable delivery
and repeated access to the undisclosed individual holding. In those games
the continuation is a classical computation on the single request per position.
No adversary has to erase anything.

\paragraph{State and readers.}
Corruption reveals ordinary pending records, not a live batch's request tapes.
Counts refer to the same saved function, not public reads or gates within a
clean evaluation. Fresh calls use fresh coins.

\begingroup
\small
\renewcommand{\arraystretch}{1.15}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.21\linewidth}YY@{}}
\toprule
Operation & State and authorized readers & Continuation or query count \\
\midrule
Ordinary pending session & Wallet retains \((s,a,Q)\); owner, ordinary calls and corruption can read it. & Reusable as data while retained; completion erases the pending record. No saved oracle. \\
Request alone, transfer or showing & Caller keeps public output only. No new private handle. & One reply or forward gate; no reread of its tape. \\
Classical batch & Only the callback's completion code reads pending data. Wallets receive just the slots in \(Y\), including openings. & One request and at most one completion per position. Delivered holdings have ordinary access. \\
Classical individual result & Public success and, on success, \(N\). Only the challenge retains the private holding. No import or labeled insertion of that handle. & One completion at most. Repeated fresh transfer or showing calls, even gates, on the exact row with both checks; no tape access. \\
Coherent batch & Private request functions survive until completion. Caller receives mask and common deliveries with openings for possible import. & Per position: one request gate, one compute and one uncompute in the single completion gate. One fresh receipt function per slot. \\
Coherent individual result & Same private continuation, but public result only. No opening or saved holding. & Same three-access limit; no subsequent private-result calls. \\
\bottomrule
\end{tabularx}\par
\endgroup

\section{Decision assumption and finite parameters}\label{sec:parameters}
The decision input has unbounded errors. Correctness on every honest tape
requires a bounded sampler. The reductions account for the difference.

All logarithms are binary. The letter \(L\) denotes chain depth throughout.
We write \(\ell\) for seed length. Parameters, including slack for coherent
comparisons, are
\begin{equation}\label{eq:parameters}
\begin{aligned}
 k&=\max(6,\lceil\log n\rceil),&B&=2^k,& w&=8k+32,& q&=2^w,\\
 P&=B^3,& J_0&=q/P,& \sigma&=B,& t&=kB^2,\\
 D&=nw,& M&=(n+1)w,& \ell&=96M,& W&=2^{\lceil\log(16M)\rceil},\\
 g&=128B,& h&=gD,& L_H&=2h,&p&=8D,\\
 \xi&=2^{-D},&\varepsilon&=\xi^8,&\Delta&=\xi^8,&
 \eta&=((2L_Ht+1)/q)^g .
\end{aligned}
\end{equation}
The decision input is \((A,b)\) for a uniform matrix \(A\) of \(m\) independent rows in
\(\mathbb Z_q^n\). In the real law \(b=As+e\bmod q\), with \emph{one} independent uniform
\(s\in\mathbb Z_q^n\), and independent integer errors of mass proportional to \(\exp(-\pi
x^2/\sigma^2)\). In the other law \(b\) is independent uniform. A signed gap is real minus
uniform for a bit test. Its advantage is the absolute gap. Assume negligible advantage for
efficient quantum tests with classical inputs and any polynomial number of rows at these very
parameters. No transfer from another error law, module or ring, or from worst-case hardness is
needed.

In particular \(q=2^{32} B^8\). Every arithmetic test on an element of
\(\mathbb Z_P\) below is an operation on a canonical representative,
with equality modulo \(P\) implemented as equality after multiplication by
\(J_0\) in \(\mathbb Z_q\). Neither modulus is treated as a field.
With \(\rho=(2L_Ht+1)/q\) we have
\begin{equation}\label{eq:margins}
\begin{gathered}
 D\ge160,\quad w\le14k,\quad D\le14Bk,\quad M\le21Bk,\quad16M\le W<32M,\\
 \ell(W+2)t<J_0/8,\qquad M^2t(BwD)<q/2,\qquad
 \rho<1/B,\qquad \eta<\xi^8 .
\end{gathered}
\end{equation}
Indeed \(k^3\le4B,\ k^5\le2B^2\) at six and the consecutive growth
ratios are below two and four respectively. The first strict margin follows
from \(8\cdot96\cdot33\cdot21^2\cdot4<2^{32}\), and the second from
\(4\cdot21^2\cdot14^2<2^{32}\). For the last two,
\(2L_Ht+1\le7169 B^4k^2\) and \(128Bk>8D\). No bound uses \(L\).

\subsection{A bounded, finite Gaussian implementation}\label{sec:sampler}

All algorithms generating errors use the same sampler. We have \(a=(Bk)^2=t^2/\sigma^2\ge 3D\) since
\(Bk\ge384\). Truncation to \([-t,t]\) discards two tails. At distance \(t+i\), \(i\ge1\), the weight is at most
\(\exp(-\pi a-2\pi ki)\). The two geometric tails together are below \(2^{-4a}\) since
\(\pi>3,\ \exp(3)>16\) and \(2/(\exp(2\pi k)-1)<1\). The normalizer is at least one.

For the remaining weights the sampler first sums \(16a\) terms of each alternating arctangent series in
\(\pi=4(\arctan(1/2)+\arctan(1/3))\). The identity follows from the tangent addition formula in
the first quadrant. Integrating the finite geometric expansion of \(1/(1+x^2)\) bounds the
remainder by the next term. The first two terms below and first term above also give
\(3<\pi<4\). The exponential series through degree four gives \(\exp(3)>16\). Round the
resulting rational down at \(32a\) fractional bits and clip to \([3,4]\). The combined error is
bounded by \(9\cdot 2^{-32a}\). For \(y=\widehat\pi x^2/\sigma^2\) the argument error is at most
\(9a2^{-32a}\le2^{-16a}\). The derivative of \(\exp(-y)\) has absolute value at most one for
\(y\ge0\).

The Taylor polynomial of degree \(m-1\), \(m=64a\), approximates \(\exp(-y)\). The sampler clips the result to \([0,1]\).
Since \(y\le4a\), the remainder is at most
\[
  (4a)^m/m!\le(4\mathrm e a/m)^m\le(3/16)^m<2^{-128a}.
\]
Here \(\mathrm e^m\ge m^m/m!\) by the series and \(\mathrm e<3\) by \(1/i!\le 2^{1-i}\) for
\(i\ge2\), strictly for \(i\ge3\). The weight at zero stays one. Normalize these rational
weights in increasing integer order, round cumulative masses down at \(16a\) fractional bits,
keep the final mass one and sample by \(16a\) fair bits. Every rational calculation uses
polynomial bit length, by counting factors in the powers, factorials, products of denominators
and sums.

Total variation (half the sum of absolute mass differences) after normalizing is at most the sum
of absolute weight errors. Divide both lists by the exact sum, at least one, and observe that
the change to renormalize the second list has sum norm at most the preceding error. Cumulative
rounding changes each interval length by at most \(2^{-16a}\). As \(t\le a\) the total distance
is at most
\[
  2^{-4a}+3(2t+1)2^{-16a}\le 2^{1-4a}\le\varepsilon .
\]
The middle inequality follows from \(3(2a+1)\le 2^{12a}\) already at \(a=1\) and by induction.
Every implemented error is bounded by \(t\). Correctness always refers to these exact
algorithms.

\subsection{Probability bookkeeping}\label{sec:probability}

Two finite distributions can be sampled jointly to agree with probability the sum of their
pointwise minimum masses, by using that common mass first and the residual laws otherwise. This
sum is one minus total variation. Independent product replacements thus cost at most the sum of
their distances. A single comparison involving at most \(P_*\) LWE rows costs at most
\(P_*\varepsilon\) in addition to the signed decision gap, by coupling its real errors. Other
local samplers stay as implemented on both sides.

One input suffices for several independent keys. Each disjoint block becomes \((A_i,b_i+A_i r_i)\) with fresh
independent uniform \(r_i\in\mathbb Z_q^n\). Conditional on the original secret the shifted
secrets \(s+r_i\) are independent uniform, independent of the matrices and errors. In the
uniform case all responses remain independent uniform. This implements one simultaneous switch
even across different public keys. None of the shifted secrets is ever a retained signing
secret. The private hash test below needs no shifts.

This coupling is only on classical key generation and local samples. For
a fixed setup tape the reduction can run the whole reversible experiment.
Section~\ref{sec:functions} gives the separate argument for changes inside
a quantum query.

\section{Direct arithmetic of a hidden row}\label{sec:circuits}
A certificate needs to check a large number of sums with bit coefficients.
Revealing an additive share in every coordinate tests a sum with one public
target. A different test is needed for bitness. For instance \(2+(-1)=1\)
would pass a sum test on two unrestricted residues. The following two tests
share their variable commitments. There is no truth table for either test.

\subsection{Keys and encodings}\label{sec:bit-keys}
A genuine key \(K=(C,y)\) has uniform \(C\in\mathbb Z_q^{\ell\times n}\)
and \(y=Cv+e\) with independent uniform \(v\) and implemented errors.
A uniform key has independent uniform entries. Write
\[
 E_K(b,r)=(C^\top r,y^\top r+J_0 b)\bmod q,\qquad
 \mathrm{res}_v(u,z)=z-v^\top u\bmod q .
\]
The decoder takes the nearest multiple of \(J_0\) on the circle, with
half-open cells \([-J_0/2,J_0/2)\), returning its index in \(\mathbb Z_P\).
A bit decoder rejects other indices. Standard seeds are independent binary
strings of length \(\ell\), one per bit. Openings always check the seed
domain, the bit or residue range and exact equality. Every seed of norm at
most \(W+2\) in maximum norm adds error at most \(\ell(W+2)t<J_0/8\).
In particular the decoder works for adversarial openings. The encodings add
and subtract exactly, with seeds added and subtracted as integers.

For uniform \(K\) let \(\delta_K\) be the distance of a standard commitment of zero to uniform
on \(M\) bits, for this fixed key. Translation gives the same distance for one. More generally
let binary \(R\) and side data \(Y\) be jointly independent of \(K\). Replacing \(E_K(b,R)\) by
independent uniform for a fixed bit, keeping \(K,Y\), costs at most
\begin{equation}\label{eq:conditional}
  \tfrac12\sqrt{2^M\,\mathbb E_Y\sum_r\Pr[R=r\mid Y]^2}.
\end{equation}
Indeed any two distinct inputs differ by a unit in one coordinate. Holding the others fixed,
that coordinate makes each of the \(n+1\) output differences uniform independently over \(K\).
Thus their collision probability is \(2^{-M}\). At fixed \(Y\), the expected sum of squared
output probabilities is the input collision probability plus \(2^{-M}\) times its complement.
Subtract \(2^{-M}\) to bound the expected sum of squared deviations from uniform by the input
collision probability. Cauchy--Schwarz on the sum over outputs, then on the expectation, gives
\eqref{eq:conditional}. In particular \(\mathbb E\delta_K\le 2^{(M-\ell)/2}/2\le\Delta\).

Also a seed uniform in \([-W,W-1]^\ell\) costs at most \(\delta_K\)
at fixed \(K\), by fixing the high part and leaving its independent low bits.
These statements refer to hiding after a key change. There is no exact
translation invariance assertion for a genuine key.

The proof key consists of \(K\) and \(D\) matrices \(B_i\in\mathbb Z_q^{(n+1)\times M}\). Its
length is \(\ell M+DM^2\) bits. In uniform mode everything is independent uniform. In extraction
mode use genuine \(K\), write \(x\in\{0,1\}^D\) for the bits of \(v\), and let \(G\) have
columns \(2^a e_j\) for each of the \(n+1\) coordinates and \(0\le a<w\) in order. Write \([z]\)
for canonical bits of a residue tuple, so \(G[z]=z\). Using a separate uniform \(s\in\mathbb
Z_q^n\) make \(DM\) LWE rows with their responses into columns \((a,s^\top a+\zeta)\) and add
\(x_iG\) to the \(i\)-th matrix of \(M\) columns. Then
\begin{equation}\label{eq:key-law}
  \nu^\top B_i=x_i\nu^\top G+\zeta_i^\top\bmod q,\qquad
  \nu=(-s,1),\qquad \|\zeta_i\|_\infty\le t .
\end{equation}
The extractor retains \(v\) when needed. Changing just the matrices with genuine \(K\) costs one
comparison: the reduction generates \(K,v\) locally and adds known offsets, which preserve
uniformity even given \(v\). Changing \(K\) with uniform matrices costs a second comparison,
which no longer needs \(v\).

\subsection{\texorpdfstring{T\kern.045em wo tests and their responses}{Two tests and their responses}}\label{sec:responses}
Consider the array of bit columns and modular rows specified below. A
row has at most \(B\) terms and has the form
\[
                 \sum_i a_i b_i=u\pmod P .
\]
All \(a_i,u\) are public for this array. A coefficient that must be
hidden is represented by bits and products before this step.
Every occurrence gets a separate column, with consecutive occurrences of
one variable linked by rows \(b_i-b_{i+1}=0\). These links use the same
columns. Thus at most three sum rows touch a column. There is also one
bit test per column. Unused private fields have their specified zero checks.
For \(V\) columns, \(J\) sum rows and sum arities totaling \(A\), the
following arrays are in column, test, repetition, argument order.

The global first message for column \(i\) is \(U_i=E_K(b_i,r_i)\) on
a standard seed. Each test has \(M\) repetitions, with independent tapes
per argument of each repetition. A sum repetition publishes
\[
 F_i=E_K(m_i,u_i),\qquad \tau=\sum_i a_i m_i\bmod P ,
 \quad m_i\leftarrow\mathbb Z_P,\quad
 u_i\leftarrow[-W,W-1]^\ell .
\]
A zero challenge opens all \(F_i\) and checks \(\tau\). A one challenge
opens \(U_i-F_i\) to \(a'_i=b_i-m_i\bmod P\) with seeds \(r_i-u_i\)
in \([1-W,W+1]^\ell\) and checks
\(\sum_i a_i a'_i=u-\tau\bmod P\).

A bit repetition publishes just \(F=E_K(m,u')\) with a fair bit \(m\)
and the same wide seed law. Put \({\bf d}=(-1,\ldots,-1)\) and
\[
 F_0=F,\qquad F_1=E_K(1,{\bf d})-F .
\]
A zero challenge opens \(F\) to a bit with wide seed. A one challenge
sends \(j=b_i\oplus m\) and opens \(U_i-F_j\) to zero with a difference
seed in the same interval as above. Here \(u'_0=u'\) and
\(u'_1={\bf d}-u'\) have exactly the same law, including the endpoints.
All stated openings are checked. These equations give perfect completeness
for every public key. In particular the subtraction uses residue arithmetic
even when the opened symbol happens to be a bit.

The length for \(s=3k,\ l=1+\log(2W)\) is exactly
\begin{equation}\label{eq:proof-length}
 {\cal L}(V,J,A)=VM+M\big[(A+V)(M+s+\ell l)+Js\big].
\end{equation}
Each repetition stores \(\tau\) only for a sum. Each answer has an \(s\)-bit
field per argument (a bit or index with zero padding for a bit test) and
\(\ell\) integers of \(l\) bits, offset by \(W\) or \(W-1\) respectively.
The verifier rejects out-of-range slots. No challenge is transmitted.
Serialize the raw \(U_i\) first, then the sum tests in row order and
the bit tests in column order. Within a test write repetitions in order;
within each write the \(F_i\) in argument order, then any \(\tau\), then
each answer's symbol and seed in argument order. A bit or index occupies
the low bit of its symbol field.

\subsection{Derivation and extraction}\label{sec:challenges}
The predicted bit is zero precisely when all \(F_i\) have residual
\(J_0m_i+[-J_0/8,J_0/8)\) for recovered residues \(m_i\), and
the recovered sum gives \(\tau\) or the recovered bit is binary as
appropriate. A valid zero answer forces prediction zero. With prediction
zero, an accepting one answer in a sum forces the decoded columns to be
\(a'_i+m_i\). In a bit test they must decode to \(m\) or \(1-m\)
according to \(j\). For the reflected choice the absolute error is
at most \(J_0/8+\ell t+\ell(W+1)t<J_0/2\), which also suffices
at the included interval endpoint. This argument allows malformed global
commitments.

The verifier must derive a challenge without reading the prediction key.
It evaluates the prediction indirectly by a deterministic public algorithm.
A binary acyclic branching program reads the secret bits \(x\) using public
transitions. For a public weight vector \(u\) a terminal of bit \(b\) is assigned \(bu\). At a
query of \(x_i\) with child vectors \(z_0,z_1\), assign
\begin{equation}\label{eq:evaluation}
  z=z_0+B_i[z_1-z_0]\pmod q.
\end{equation}
Decompose the residue difference. Evaluate once per node in reverse topological order. By
\eqref{eq:key-law}, \(\nu^\top z=\nu^\top z_{x_i}+\zeta_i^\top[z_1-z_0]\) modulo \(q\). The
extra term has a lift of magnitude at most \(Mt\) regardless of dependencies on the same
matrices. Following the selected path therefore gives a root error at most \(dMt\) relative to
the projection of the correct terminal when path length is at most \(d\).

For a public tuple \((u,z)\), compute the top \(3k+3\) bits of
\[
  z+\sum_{j=1}^n\sum_{a=0}^{w-1} x_{j,a}(-2^a u_j\bmod q)\pmod q .
\]
These bits identify the narrow intervals exactly, including modular wraparound.
The low three of them must be 0 or 7, adding one to the high part in the
second case. In each binary column from low to high, the accumulator starts
at the incoming carry plus the bit of \(z\). It adds each public coefficient
bit times the corresponding secret bit. The emitted bit is its parity and the
outgoing carry its quotient by two. A carry at most \(D\) gives an accumulator
at most \(2D+1\), proving the invariant by induction. The program keeps a
running row sum modulo \(P\), a validity bit, counters and the current high
bits. It reads at most \(d_0=B wD\) secret bits along any path, counting
repeated reads. Each register has polynomially many states and the number
of simultaneously live counters is constant. All reads, including zero
coefficients, have a fixed schedule. Transitions use the public parameters
and first messages, never a private key at verification time.

The public vectors depend on the branching graph, not just its Boolean function.
Each repetition has one layer per read in lexicographic order of argument,
binary column, coordinate \(j\), then exponent \(a\), all increasing. There is exactly one node
per layer and register tuple (accumulator, high prefix, sum, validity),
including unreachable tuples in the stated ranges. Initially all are zero
except validity, which is one, and the first accumulator includes the first
bit of \(z\). Edges 0 and 1 perform the indicated addition. At a column end
emit parity, retaining just the requested high bits in their original order;
initialize the next accumulator with quotient plus the next tuple bit.
At argument end discard overflow, test the octant, use the high part plus
the indicator of octant 7 modulo \(P\), and add its weighted value to the
sum. For a bit test use weight one and check binarity. Accumulate validity
by AND and reset the prefix and carry between arguments. An out-of-range
transition goes to the all-zero invalid state. After the last argument go
to terminal zero exactly for a valid result satisfying the final test
(sum equal to \(\tau\) for a sum); otherwise go to one. Share these two
terminals within the repetition. Do not prune, merge or shortcut other
nodes, even for equal successors. Evaluate layers backwards, tuples in
lexicographic order within each layer. The inner word checks use this same graph.

The weight of repetition \(r\) is column \(r\) of \(G\). The \(M\) roots for one test
sum to \(Z\). The half-period shift in the challenge vector
\begin{equation}\label{eq:challenge}
  c=[Z+(q/2)e_{n+1}]
\end{equation}
forces a disagreement. Indeed, for the prediction vector \(f\), \(\nu^\top(Z-Gf)\) has a lift
of magnitude at most \(M^2td_0<q/2\) by \eqref{eq:margins}. Equality \(c=f\) would give residue
\(-q/2\) since \(\nu_{n+1}=1\). Thus there is a disagreement for \emph{every} test. In an
accepting proof it must be a 1-response at prediction zero. Every column therefore decodes to a bit. All rows, including the copy
links, hold for the same decoding. There is no union bound over statements.
We call the array of first messages and responses a row certificate.
The bound \(M^2td_0\) concerns one test only. A lower certificate
inside a higher one is checked by exact word arithmetic on its bytes.
The higher test starts with its own public prediction on fresh tuples.
Induction through the layout therefore preserves the same bound for
each test at all row indices. In particular the two margins
\[
 \frac{q(n,L)}{8P}-\ell(W+2)t,\qquad
 \frac{q(n,L)}{2}-M^2tBwD
\]
are strictly positive and constant as functions of \(L\), even if
the final selected route has exactly \(L\) edges.

\subsection{Hiding after adaptive selection}\label{sec:hiding}
An adversary can choose the candidate states after seeing the public setup.
We therefore bound the distance before averaging over the key. At fixed \(K\) and arbitrary evaluation matrices,
two satisfying fillings of the same public array have certificate distance
\begin{equation}\label{eq:hiding}
            \mathrm{TV}\le V\Theta_K,\qquad
            \mathbb E_{K\ {\rm uniform}}\Theta_K\le\Delta .
\end{equation}
The array can have correlated rows. In particular, changing one summand
while holding all other summands fixed need not preserve a solution.

First replace all \(U,F\) by independent uniform tuples, keeping the
masks, including the sums \(\tau\). Then draw seeds conditionally on
the tuples and their symbols. An impossible fiber uses an arbitrary fixed
seed. This costs at most \((V+M(A+V))\delta_K\) per endpoint by conditioning
first on all symbols. In the original distribution the conditional seeds
are independent over individual tuples, since selection uses only public
first messages. No conditional sampler is required of the algorithms.

With uniform tuples the two fillings can now share \(U,F,\tau\) and
all challenges. To see this, for any fixed tuples and targets, masks are
uniform on each sum fiber and independent across repetitions. Leave them
alone at zero, and at one add \(b'_i-b_i\) in each coordinate.
This is a bijection of the fiber because both fillings satisfy the row.
It preserves the exposed differences. For the bit test at one flip the
mask by \(b'_i\oplus b_i\) to preserve the exposed index. At zero keep
the mask. This proves equality of these laws even for a nonunit row.
After fixing the coupled masks and first messages, response seed laws are
products over columns, with the same \(r_i\) shared within a column.

The shared seed makes a column, rather than a single occurrence, the unit of
comparison. For a column with \(s'\le4M\) occurrences we first force a pattern
of zeros and ones and, for bit ones, a reflected or direct choice. Write \(Y\)
for the exposed seed list. In the original seed law
this list has one common distribution for the two fillings. At a zero
it contains a fresh wide seed, at a one a difference of the shared binary
seed and a fresh wide seed. Reflection preserves the latter law. Given the
exposed answers, \(Y\) and \(U_i\), reconstruct all \(F\)'s, by computing
directly at zero and subtracting the opened difference at one, reversing
a reflection if needed. This map is common to both fillings.

For \(s_1\) ones, the two possible translated intervals in a coordinate
overlap in a fraction \(1-1/(2W)\). The posterior seed bit is fair if
all differences are in the overlap and determined otherwise. Coordinates
factor. Thus
\begin{equation}\label{eq:entropy}
 \mathbb E_Y\sum_r\Pr[r\mid Y]^2
   =\big(1-\tfrac12(1-1/(2W))^{s_1}\big)^\ell
   \le(5/8)^\ell\le2^{-\ell/2}.
\end{equation}
Let \(\gamma_{K,s',c}\) be the distance of \((Y,U_i)\) from the same \(Y\)
with independent uniform \(U_i\), for pattern \(c\). Translation makes
it independent of the bit. Equation~\eqref{eq:conditional} gives
\(\mathbb E\gamma_{K,s',c}\le 2^{(M-\ell/2)/2}/2\).
By the common reconstruction the two original joint laws of
\((U_i,F_{\rm incident},Y)\) differ by at most \(2\gamma_{K,s',c}\).
Making their tuple marginals uniform while keeping their conditional seed
kernels costs at most another \(2(1+s')\delta_K\). The resulting distance
is precisely the uniform average of conditional distances, including any
empty fibers.

For actual challenges, first fix all masks on the first side, independently
of the replacement tuples. For a forced local pattern the other incident
masks are then fixed by the bijections, even if choices outside the column
vary. The integral of the nonnegative conditional distance restricted to
tuples inducing that pattern is bounded by the unrestricted integral just
computed. Summing over at most \(3^{s'}\) local patterns bounds the column
cost. There is no division by the probability of any pattern. A product
coupling of the conditional kernels, followed by restoring the two genuine
marginals, proves \eqref{eq:hiding} with
\[
 \Theta_K=2(1+4M)\delta_K+
 \sum_{s'=0}^{4M}\ \sum_{c\in\{0,1,2\}^{s'}}
       \big(2\gamma_{K,s',c}+2(1+s')\delta_K\big).
\]
Here 2 denotes reflected difference, with the same \(\gamma\) law.
There are fewer than \(2^{8M+2}\) terms and
\(\mathbb E\delta_K\le 2^{-47M}/2\), \(4M+1\le 2^M\).
Consequently the expectation is at most \(2^{-8D}\). Fixing a key first
and then bounding a whole workload by its worst counts avoids any
independence assumption on adaptively selected witnesses.

\section{Arithmetic of the credential fields}\label{sec:native}

Checking an inner receipt repeatedly multiplies a \emph{public} matrix by a vector
of hidden bits. A separate addition circuit for each word of each summand
would lose a factor in this step. We split the equation at digit boundaries
instead.

\paragraph{Bit and index rows.}
All values in the array are bit columns. An unsigned \(b\)-bit field
represents \(\sum_{i<b}2^i z_i\), in low-first order. Public fields are
constants or fixed by singleton rows. Negation is \(x+y=1\).
The row \(x+y=2p+r\) gives the product \(p\) and XOR \(r\)
simultaneously by the four possible binary inputs. OR is \(p+r\).
A selection with selector \(t\) is \(t x+(1-t)y\), made from those
products. Equality of strings is the product of negated XORs. A less-than
indicator for \(x<y\) is the OR over positions \(i\) of
\((1-x_i)y_i\prod_{j>i}(1-(x_j\oplus y_j))\).
An asserted bit is fixed to one. Empty conjunctions hold. Repeated bits
and long expressions use the occurrence links above. All small equalities
are unambiguous modulo \(P\).

An index selects by the equality indicators against the in-range constants,
requiring membership. The selected bit is the OR of the pairwise products
of indicators and entries. For a conditional assertion of a modular row
\(\sum a_i z_i=u\), multiply each bit by the activation bit and replace
the right side by that bit times \(u\). Splitting into bounded sums occurs
after gating. Alternatively an asserted Boolean result is gated by requiring
the product of its negation and the activation to vanish. Inactive private
input slots are zero. Deterministic intermediate values are computed even
for padded inputs, with failed parses returning a zero validity bit.
For a conditional modular check one can always compute its left side
first and gate the equality. In particular a total test computes its
validity bit with unconditional intermediate equations and gates only
the final requirement that this bit equal one. This convention applies
to a whole inactive choice, even for invalid zero-filled subrecords.
Out-of-range selections return a zero dummy with a false validity bit. These rules also describe a disjoint choice of two
openings. No division by a selector occurs.

\paragraph{Word rows.}
For a word equation \(z=\sum_j a_j b_j\bmod 2^v\), \(v=w\) or
\(v=3k\), coefficients are reduced first, including negative ones.
Constants can use a fixed one. A hidden coefficient times a bit is
expanded by products with its digits in base two. Split the summands in
order into blocks of at most \(B/4\). Start with a zero word, and write
\(d_i=2^{\min(k,v-ik)}\) for the radix at position \(i\), starting at
zero while \(ik<v\). Denote old and new accumulator digits by \(x_i,y_i\).
With digit \(a_{ji}\) of the coefficient the block rows are
\begin{equation}\label{eq:carry}
 x_i+\sum_{j\ {\rm in\ block}} a_{ji}b_j+c_i-y_i-d_i c_{i+1}=0\pmod P,
 \qquad c_0=0 .
\end{equation}
Digits have their actual bit widths. Carries have \(k\) bits. Only the
final overflow of each word is discarded. Each side of the integer equality
is below \(B^3\), since \(B\ge64\) and all digits and carries are below
\(B\). Thus there is no unintended wrap. The true next carry is at most
\(B/4+1\) by induction, also when \(d_i<B\). The arity is at most
\(B/4+4k\le B\). The last word equals \(z\) bit by bit. Telescoping with
the digit weights proves the equation, and ordinary remainder and quotient
give a filling in the converse direction. A sum with no terms has value
zero. A public equality with no private column is checked directly,
or given a dummy zero column with a singleton constraint. Signed seeds are their unsigned field minus the public offset.
For long bit strings, there are at most 14 digit positions per word,
so a public dot product with \(m>0\) bit terms uses
\(O(m+k\lceil4m/B\rceil)\) argument occurrences before the constant-factor
copy step. This removes the per-summand word-length factor of the
bit-by-bit ripple implementation for dense public products.

\paragraph{Nested checks.}
For every commitment, including \(U_i-F_i\) and its reflected version,
the \(j\)-th word equation is
\[
 z_j=\sum_{\alpha=1}^{\ell}(C\mid y)_{\alpha j}r_\alpha+
        {\bf1}_{j=n+1}J_0 b \pmod q .
\]
Equation~\eqref{eq:carry} applies also with subtraction on either side.
For a hidden row certificate verification, recompute every public challenge
as follows. Each node with child vectors \(z_0,z_1\) has difference words
\(d=z_1-z_0\), and word \(j\) of its output obeys
\[
 z_j=(z_0)_j+\sum_\alpha (B_i)_{j\alpha}[d]_\alpha\bmod q .
\]
Terminals and sums of roots obey \eqref{eq:challenge}. In unrolling the
residual program, the accumulator state, carry, emitted prefix, running
sum and counters range over the public finite bounds of
Section~\ref{sec:challenges}. For a fixed state and secret-bit edge
\(b=0,1\), the next accumulator is the current one plus \(b\) times the
specified coefficient bit, with the public tuple bit inserted at column
start. The coefficient is \(-2^a u_j\bmod q\), computed by the word rule.
Parity and shifting at a column boundary read off the corresponding bits.
The interval test and sum update are equality, addition and selection as
above. If any of these transition data are hidden, the resulting state
selects the child vector by the index rows. Equivalently a public loop over
states tests the stated transitions, selecting one successor per edge.
This gives the same two children in \eqref{eq:evaluation}, without access
to any decoder. The corresponding challenge bit selects the required
opening checks. The only inner certificates verified this way are the
bank authorization and the lower credential types specified below.

\paragraph{Parsing and policy rows.}
A framed string of declared length \(j\) has \(j\) initial ones, a zero,
then \(j\) bits. Index comparisons enforce the header and the final
zero padding. A scan starts at offset zero and advances by \(2j+1\)
for each such field, checking capacity before each read and equality to
the final count. Unary lists use their count and a bounded scan, with
a live bit for each position. Nonmodular counters have one more bit than
the largest possible intermediate value and checked upper bounds. They
can be incremented by \(x+y+c=2c'+r\) on single bits with zero initial
carry. All indices, offsets, comparisons and padding in the formulas
below use these rows. A public policy consists of indexed input bits,
AND, OR and NOT instructions with earlier arguments and an output
position. Encode a policy as a framed pair whose first field is the counted list of
framed instruction triples (framed once as the first tuple field) and whose
second field is the output index \(j\) encoded as the unary string \(1^j\),
framed once, with \(1\le j\) at most the instruction count; offers, showings,
and nested checks all use this same parse. Each instruction triple consists
of a two-bit opcode (\(0,1,2,3\) in the order input, AND, OR, NOT) followed
by two unary indices, each framed once inside the triple. Indices start at
one; an unused second operand is zero (encoded as the empty unary string \(1^0\)). Each instruction selects its arguments by index, applies the
displayed bit equations and selects by opcode. A bad opcode or index
fails. When a policy is hidden in a receipt or showing, the padded
instruction count bounds the scan.

Only public capacities determine array sizes. A variable hidden length can
be handled by scanning all permitted lengths, checking the chosen one and
masking the other validity tests. Length-indexed inner layouts can be
enumerated by their aggregate sizes as specified in Section~\ref{sec:sizes},
without enumerating a tuple of individual field lengths. In particular, the
rows above describe the arithmetic of the listed algorithms directly.
There is no universal machine transcript, garbled gate table or external
proof call.

\paragraph{Common row order.}
Generation, verification and nested verification must agree on tape positions.
Their common public layout visits predicates in the stated order, loops by
increasing index and operands from left to right. It evaluates named results
once, expands unnamed expressions in postorder and folds multi-input operations
from the left. The word rule fills consecutive blocks before the last partial
block. Unconditional public constants are checked directly. A conditional test
computes the total validity bit and gates its final assertion. Only the private
inputs of the inactive alternative must be zero, not its intermediate results.
Neither a witness, a failed parse nor a public coefficient value changes the
layout. Occurrences are numbered by row and then term, even for zero coefficients.
Consecutive copy links follow in order of first occurrence of the variable,
then in chain order, with no further column splitting. This order fixes the tape
and response positions in Section~\ref{sec:responses}.

\section{Hashing and private authorizations}\label{sec:hashing}

A receipt can refer to an earlier row by its digest and state commitment.
The same hash family also names banks of openings. In either role the pair
that matters may become known only at the end of the interaction.

\subsection{One comparison for any selected collision}\label{sec:collisions}

Once in the common setup sample \(g\) independent uniform matrices \(A_j\in\mathbb Z_q^{L_H\times
n}\). On a binary string \(X\) of length \(L_H\), concatenate the canonical bits of \(A_j^\top
X\) to form \(H(X)\) of length \(h\). A collision gives \(z=X-X'\ne0\) with entries in
\(\{-1,0,1\}\) and \(A_j^\top z=0\) for all \(j\).

The roles share the matrices, drawn from disjoint blocks of one decision
input. The responses remain private until the selection of one collision.
With no selection the test returns zero. Otherwise it returns the bit testing
\begin{equation}\label{eq:collision-test}
  |z^\top b_j|_q\le L_Ht
  \quad\text{for every matrix block},
\end{equation}
where \(|\cdot|_q\) is the smallest absolute lift. With implemented real errors every collision
passes. With uniform responses the conditional probability is exactly \(\eta\), since one
difference entry is a unit and the blocks are disjoint. The view used to select has identical
law on the two sides. For the signed gap \(d_c\) of this test,
\begin{equation}\label{eq:collision-bound}
  \Pr[\text{selection}]\le d_c+P_*\varepsilon+\eta .
\end{equation}
Indeed the bounded-error gap is \((1-\eta)\Pr[\text{selection}]\). This handles a choice made after seeing the user, time and target. The symbol \(P_*\) in this error charge denotes a row budget only.

An independent uniform opening \(X\) seen only through \(H(X)\) can be guessed with probability
at most \(2^{h-L_H}=2^{-h}\). Given the matrices, sum over fibers. Conditional on a hash the
point is uniform in the fiber and the probabilities of outputting the different points sum to at
most one, even for a quantum computation using only the hash. There are at most \(2^h\) fibers.
For an adaptive allocation fix the history just before the draw. Stop this estimate at the first
direct use of the opening, returning an arbitrary dummy on stopped histories. The chance of
selecting that opening and guessing it \emph{before} that use is bounded by the same
calculation. Sum over a deterministic upper bound on allocations. Selection and the candidate
must be determined before looking at the selected unused opening.

\subsection{Digest and one-time banks}\label{sec:banks}

For a tuple let \(u\) be its canonical encoding. Form \(u1 0^{|u|}\) and prepend the fewest
zeros making the length a multiple of \(h\). Starting at \(0^h\), process each \(h\)-bit chunk
\(a\) by replacing the state by \(H(\text{state}\Vert a)\). Denote the final digest by \(H^*\).
These streams are suffix-free. The final zero run determines \(|u|\), hence the total length and
padding. Given distinct tuples with equal final digest, walk backwards while both final inputs
are equal. This forces equality of the preceding states and chunks. Before running out of a
stream one encounters different inputs with equal outputs, giving a collision.

The compression equation for each output coordinate is
\(z_{ij}=\sum_\alpha(A_i)_{\alpha j}X_\alpha\bmod q\).
All matrix entries are public, so \eqref{eq:carry} applies without
hidden coefficient products. Digest states use the same equation on the
previous word bits and the next chunk. Padding and suffix scans use the
index rules. The notation \(H\) for a hash is distinguished by its argument
from a public table.

In particular the encoded bank length in a digest is the unary string
\(1^m\) before framing. Lengths of variable tuples are determined by
their canonical encodings, and fixed tags are distinct ASCII strings.

A bank of length \(m>0\) has independent uniform \(L_H\)-bit openings
\(X_{j,b}\) at \(1\le j\le m,\ b\in\{0,1\}\). Its public list \(P_b\)
contains their hashes in position and bit order. A payload \(a\) of
exactly \(m\) bits selects \(X_{j,a_j}\) at each position. Verification
requires
\[
 H(X'_j)=(1-a_j)(P_b)_{j,0}+a_j(P_b)_{j,1}
 \quad\text{bit by bit}.
\]
The bank name is \(H^*(\mathrm{role},m,P_b)\), with role
\(\mathrm{participant}\) or \(\langle\mathrm{finish},t\rangle\).
For the online banks only, the actual selection string for a canonically
framed payload \(v\) containing the designated \(a\)-bit nonce is
\begin{equation}\label{eq:select}
                 \mathcal B(v)=\nu\Vert H^*(v).
\end{equation}
Here \(H^*(v)\) hashes the already framed bytes of \(v\).
All lengths used in the hash are determined by the framing convention.
The verifier reads the nonce from that very payload. The \(a\) nonce
bits are selected directly, including when the digest already binds them.
Both parts matter for the reduction in Section~\ref{sec:projection}.
The two roles use distinct payload tags.
For a classical bank used on a single digest, changing the original hashed
object gives a digest collision or a changed position. Changing an opening
on the same bit gives a compression collision. At a never-used position a
different preimage gives a collision and the original one is an exact guess.
This classical argument only applies to the following auxiliary trees.

\subsection{Private trees}\label{sec:tree}
A depth \(p\) tree has banks of length \(h\). Internal objects consist of two public banks in order, leaves of one public
bank padded on the right with zeros. All objects have \(4h^2\) bits. A fresh internal root is published. Only a security experiment keeps its openings. It assigns successive leaves
in index order per key, making visited children lazily with independent fresh banks. For an edge
of index bit \(b\), bank \(b\) of its parent certifies \(H^*(\mathrm{edge},\mathrm{child})\). Reuse the
identical object and certificate on a repeated edge. At the leaf certify \(H^*(\mathrm{leaf},f)\). A path
witness for \(\mathcal T(f)\) consists of the \(p\) index bits, the \(p\) child objects, the
\(p\) edge certificates and the leaf certificate. Check from the public root including leaf
padding and the label digest. Its length is
\[
  p+4ph^2+(p+1)hL_H .
\]

Compare a valid witness for a previously uncertified label to the logged path at that index. At
the first unvisited edge the specified parent bank is unused. A different object at a visited
edge gives a collision of digests or a changed digest for the bank. A changed certificate on the
identical object gives a bank collision. If the edges all agree, that leaf was used and the new
label differs from its label. Compare its digest and certificate in the same way. Thus there is
one efficiently selected collision or exact guess. This argument uses the current log only.

Here \(f\) is a bank name, with domain-separated edge and leaf digests.
Every index bit selects the corresponding parent bank with the index rule.
The edge digest is \(H^*(\mathrm{edge},\mathrm{child})\) throughout.
This construction uses no online tree updates by a real participant.
Each path costs at most \(4hp\) newly allocated openings after the root,
and the root costs \(4h\). In the reductions leaves are allocated in
order, once per reserved name, including unused reservations. The overflow
case is covered in Section~\ref{sec:loss}.

\section{Blind issuance and private delegation}\label{sec:credentials}
The sender must authorize a grant without revealing which key signed it.
The recipient, in turn, must be able to certify receipt without opening
the grant. The two proof keys below separate bank authorization from the
credential checks that use it.

\subsection{Setup and bank authorization}\label{sec:setup}
The setup publishes the hash family, two independent row keys \(K_A^+,K_D^+\)
(including their evaluation matrices), a fresh auxiliary tree root \(T_*\),
two independent genuine bit keys \(K_U,K_C\) and \(Y=E_{K_D}(0,r_*)\)
for a standard seed. Here \(K_D\) is the commitment part of \(K_D^+\).
The authorization key \(K_A^+\) is uniform, the credential key \(K_D^+\)
is in extraction mode. Only \(v_C\) is retained for opening. The setup length
is
\[
  gL_HD+2(\ell M+DM^2)+4h^2+2\ell M+M\quad\text{bits}.
\]
A principal publishes \(P_{\rm id}=(u_0,T)\) with \(u_0=H(X)\)
for uniform \(X\) of length \(L_H\) and an independent internal tree root.
Only \(X\) and public data are retained. The matching predicate for a
supplied key is the length check and \(H(X)=u_0\). Below, \(P\) in a
state denotes the principal key.

For a participant message \(m\), a new participant bank of name \(b\)
is authorized by an array \(\phi\) under \(K_A^+\) with choice bit
\(t_A\). Its rows are
\begin{equation}\label{eq:signature-relation}
 (1-t_A)(H(X')-u_0)=0,\qquad
 t_A(1-\mathrm{Path}_T(b))=0 ,
\end{equation}
where the first is coordinatewise on bits and the second checks exactly
the path of Section~\ref{sec:tree}. An honest participant uses \(t_A=0,X'=X\).
Path fields are inactive. For
\(v=\langle\mathrm{participant},P_{\rm id},m,\phi\rangle\) the bank
selects \(\mathcal B(v)\) using the nonce of the unique designated
label in \(m_R,m_G\) or \(m_S\). Only these messages are signed.
Write the resulting signature as \(\sigma=(P_b,\phi,(X'_j)_{j\le a+h})\),
where \(P_b\) is the bank list. The notation \(\mathsf{SV}\) below
means precisely checking length, recomputing \(b\), verifying \(\phi\)
by the two row tests and checking all selected opening hashes on
\(\mathcal B(v)\). The shape of \(\phi\) depends only on \(n\),
since \(b\) has \(h\) bits. Its length \({\cal L}_A\) follows from
\eqref{eq:proof-length}. At nonce width \(a\) the exact signature length is
\[
                    s_A(a)={\cal L}_A+(2h+L_H)(a+h).
\]
Tags have their fixed public bit lengths. The authorization array is
prepared once per reserved participant bank before addressing the call.
It is independent of the message. Keys for supplied external secrets
use the same rule or ordinary local generation. At no point does the
protocol ask another party for a proof of a circuit.

\subsection{Typed arrays and opening}\label{sec:boxes}
There are four fixed layouts. The statement includes the type, all
clear fields, any \(U,C\) and \(F=(f,\nu)\). For \(G,N,S\) there is
a padded \(b_t\)-bit record \(d\) with the fields below. The public
words obey
\begin{equation}\label{eq:box}
 U=E_{K_U}(d;u),\qquad C=E_{K_C}(d\Vert u;v),
\end{equation}
where this notation means one standard seed per bit, of total lengths
\(b_t\ell\) and \(b_t(1+\ell)\ell\), respectively. For \(R\) there
are just the request fields and no box words. A single array \(\psi\)
under \(K_D^+\) has bit \(t_D\). For every residual \(a\) of the stated
type's primary equations, including \eqref{eq:box} where applicable,
the rows require \((1-t_D)a=0\). In the same array the remaining rows
require
\begin{equation}\label{eq:permit}
 t_D(E_{K_D}(1,r')-Y)=0,\qquad
 t_D(1-\mathrm{Path}_{T_*}(f))=0 .
\end{equation}
The seed \(r'\) is binary. All equations use Section~\ref{sec:native}.
For word equalities the gated comparison can be made on output bits.
Ordinary generation sets \(t_D=0\). The inactive slot has zero private
inputs. Clear syntax, lengths and the stated public checks are always
required, independently of \(t_D\).

Separate the external input \(e_t\), the box words and the proof label.
In the order \(R,G,N,S\), the external strings are
\[
 \langle c,o,R\rangle,\quad \langle c,L_G,Q\rangle,\quad
 \langle c,L_N,D_N\rangle,\quad z .
\]
Thus \(x_R=e_R\) for a request and \(x_t=e_t\Vert U\Vert C\) otherwise. Here \(U,C\)
are raw fixed arrays; \(F=f\Vert\nu\) is raw and is not part of \(x_t\).
The finish payload is
\[
       v_F=\langle\mathrm{finish},t,x_t,F,\psi\rangle .
\]
A new finish bank of name \(f\) selects on \(\mathcal B(v_F)\)
with the nonce in \(F\).
The typed proof \(\pi\) consists of \(F,\psi\), the finish public list and
the selected openings in order, all raw, as are the three fixed parts of
a participant signature. Verification recomputes the name and
the rows, then tests every selected hash. This is the meaning of
\(\mathsf{Check}_t\). Name lengths, all branch capacities and the
length of \(\psi\) are known before drawing this bank. Only its public
name and nonce enter earlier steps. In particular there is no occurrence
of its public list inside its own selected payload. A canonical object
is \(\langle t,x_t,\pi\rangle\) even when a common prefix travels once.
This is also the representation of a nested object, including \(Q\), and
of the node hashed for a projection. A canonical pair for freshness or
refusal compares precisely these bytes. Inside a hidden verification the bank name and selection
digest use the exact iterated word equations of Section~\ref{sec:banks}.

For definiteness the array for authorization is ordered by the preimage
hash, the path levels in increasing order and the leaf. The credential
array follows the order of the fields and checks below, followed by
the auxiliary slot. Each computation allocates a column for a new bit
value and reuses the input bit indices before the occurrence step.
All equality, ordering and nonzero predicates mentioned below use the
index rows. For example, with presence bits \(a_i,b_i\) and value
bits \(x_{ij},y_{ij}\), attenuation asserts
\[
 a_i(1-b_i)=0,\quad a_i(x_{ij}-y_{ij})=0,\quad
 (1-a_i)x_{ij}=(1-b_i)y_{ij}=0 .
\]
An asserted inclusion in a trust list is the OR of the equality
indicators. An embedding checks membership, equality at the selected
positions and the strict adjacent index comparisons. These checks are
made on actual bits, including zero padding.

In real setup the decoder of \(K_D\) rules out \(t_D=1\) by the
equation for \(Y\). Every accepting real array therefore gives all
primary fields via column decoding with that decoder. The security
experiment may keep the decoder at setup. A participant never needs it.
To open a verified box the authority decodes \(C\) under \(v_C\), parses
\(d,u\), and returns them if the public judge accepts. The judge checks
local verification, the specified record checks and \(U=E_{K_U}(d;u)\).
Otherwise it returns failure. Real extraction gives the decoded \(d,u\)
and every judge-accepted \(d\) is the decoding of \(U\), even if opening
seeds are nonunique. Requests have no such opening interface.

\subsection{Issuing and delegating}\label{sec:operations}
A sender can issue directly as a trusted root or delegate from a certified state. Both
roles use the same message format. The recipient need not learn which role was used.

\subsubsection{Policy, state and offer}\label{sec:policy}

A public profile \(c\) fixes AC or DAC, a nonempty explicit list of trusted root keys, a slot
count, slot widths, a maximum offer size and a unary address allowance. Lists whose order
has no meaning are canonically sorted. A state
\[
                        s=(P,A,e)
\]
contains the holder key, slots with a presence bit and padded string each, and the
further-delegation bit. Require absent slots to be zero filled and AC to have \(e=0\). Every
state of this profile has the same length \(a_c\). Write \(A'\preceq A\) for retaining any
subset of the present slots, without changing their values.

Fields always occur in displayed order. The encoding of \(c\) is the framed tuple of
mode (zero for AC, one for DAC), trust list, unary slot count, raw array
of that many unary widths each terminated by zero and right zero-padded
to one plus the maximum width, unary offer bound and unary allowance.
A key is raw \(u_0\Vert T\); a state is a raw key, slot
array and bit. Each present slot stores its bit and a padded string at the
common width, respecting its own bound; an absent slot is entirely zero.
The maximum of an empty width array is zero. An offer pads a tuple of
context, policy and a raw flag followed by the slot array (zero flag and
all zeroes for free). Encode \(z\) as the tuple in Section~\ref{sec:presentation};
the schema is the count and widths as in \(c\), disclosures a sorted list
of framed pairs of unary index and value, with no index repeated. Policy
inputs are the state bits for an offer and the padded encoding of
\(\langle s,c\rangle\) for a showing, in wire order (append zeroes to
\(b\) bits without a second frame).

An offer \(o\) consists of public context, a Boolean circuit \(F\) on the state and either a
ceiling vector \(B_o\) or the symbol free. The offer is padded to its profile bound. Define
\begin{equation}\label{eq:allowed}
 \mathsf{Allowed}(c,o,s) =
 \mathsf{WellFormed}(c,o,s)\land F(s)
 \land [\,o\text{ is free}\ \lor\ A\preceq B_o\,].
\end{equation}
A root can offer either form. A nonroot must offer a ceiling with \(B_o\preceq A_{\rm parent}\).
It can offer just the rights to be passed, without disclosing any dropped slot. The recipient
can take a private subset and choose a private key. A free root offer can certify arbitrary
hidden strings satisfying the issuer's predicate, for example a range and a relation to other
slots. The issuer learns the public predicate and successful qualification. It does not receive
the inputs. A ceiling intentionally discloses its listed values. A root can use a ceiling too,
so the role need not be identified by the offer. Failure to meet an advertised condition is not
an indistinguishability challenge.

\subsubsection{Public tables and common covers}\label{sec:tables}

A normalized certificate \(N\) has external input \(e_N=\langle c,L_N,D_N\rangle\), where \(D_N\) is a standard
\(K_U\) commitment to one state, of length \(a_cM\). Here \(D_N\) is a string, distinct from the
parameter \(D=nw\). For the full canonical row object define
\(I(N)=H^*(\mathrm{node},N)\). Its public projection is
\begin{equation}\label{eq:projection}
  \lambda(N)=(I(N),D_N).
\end{equation}
The list \(L_N\) contains just projections of the same profile. It contains \emph{no proofs} of
earlier rows.

A projection is a raw digest followed by the commitment. A table \(H\) of
profile \(c\) is a counted list of framed pairs \(\langle N_i,\rho_i\rangle\).
The raw vector \(\rho_i\), with entries of width \(\lceil\log_2 i\rceil\),
has length \(|L_{N_i}|\) and entries in \(\{1,\ldots,i-1\}\). Check the profile, local \(N_i\)
verification and
\begin{equation}\label{eq:table}
                L_{N_i}[k]=\lambda(N_{\rho_i[k]})
                \quad\text{for every }k.
\end{equation}
The empty table is legal. Write \(L(H)\) for the projections in table order. All rows and
references are checked, without trying to identify a path. Tables can be concatenated by
offsetting the second table's references. No signature or proof changes. Repeated rows are
allowed. Hence two entirely separate histories can always be placed in one public cover. A
signer uses a row index in this common cover privately. A user can maintain the table
incrementally or receive the whole table as public data. There is no externally trusted table
root.

An offer uses the full common table. For example, the parties can start with previously
announced certificates in insertion order and add supplied packets before the offer.
Both parties check the table independently. Nothing in the message prunes the table for
a particular sender or singles out an index. The security checks also work on other tables,
even adversarially constructed ones. The privacy comparison fixes the public data on the wire.

For the default session rule, publish each normalized row as a public output of completion, in
an agreed public order independent of the matching of requests to recipients. Freeze the current
flat list for the offer. A participant can send the list, or both ends can expand references
from a cache. Reject a different cover before looking up a private input. Import a supplied
external packet by appending its literal rows with offset references. In a batch, keep the
common prefix once, append any external packets once each, then append the new rows in delivery
order. All pending covers embed in the enlarged list. Where two unrelated packets must be merged
one may always use literal concatenation. External packets count by their explicit sizes. Honest
calls on the session table never repeatedly concatenate copies of that table.

Under this rule \emph{every} pair of prior session holdings of the profile is already covered.
The cover is a deterministic function of prior public traffic. There is no candidate-specific
addition to the reply. Substituting this function for the cover input in the experiment below
therefore proves the same bound for an arbitrary pair of eligible prior session holdings. This
does not require a consistency service. Peers who disagree on the public inputs can fail to
transact. They must still check all received rows and references locally.

\subsubsection{First message from the holder}\label{sec:request}

For an allowed state \(s=(P,A,e)\) the holder samples a fresh standard seed \(a\), computes
\(R=E_{K_U}(s;a)\), prepares a proof label \(F_R\) and signs with the holder key
\[
                 m_R=\langle\text{request},c,o,R,F_R\rangle .
\]
The message is \(Q=(c,o,R,\pi_R)\), with the type \(R\) proof on \((c,o,R)\) of
\begin{equation}\label{eq:request}
    \mathsf{Allowed}(c,o,s),\qquad R=E_{K_U}(s;a),\qquad
    \mathsf{SV}_P(m_R,\sigma_R)=1.
\end{equation}
The signature is a witness. This proof has no box. Anyone can verify the request. The holder retains
\(s,a,Q\) for completion and sends no clear identifier. A sender gets the request and
public cover only. It need not look up the holder. A hidden key can be a newly generated key or
an existing one. In the privacy experiment generate both candidate keys before the comparison if
registration is public.

\subsubsection{Sender reply}\label{sec:reply}

The sender verifies the request, offer and cover \(H\). With \(L_G=L(H)\) and a fresh
label \(F_G\), the sender makes one of two private choices.

\begin{itemize}
\item At index \(j=0\), take \(P_-\) in the trusted list and the canonical empty parent fields.
Require a matching signing secret.
\item At index \(j>0\), require DAC, a row in range, a state \(s_-=(P_-,A_-,1)\), and standard
opening \(r_-\) of the second component of \(L_G[j]\) to \(s_-\). Require a matching signer and
a ceiling \(B_o\preceq A_-\).
\end{itemize}

The parent name is \(i_-=\bot\) at zero and the first component of \(L_G[j]\) otherwise.
The sender signs exactly
\begin{equation}\label{eq:grant}
 m_G=\langle\text{edge},c,L_G,Q,F_G,j,i_-,P_-,s_-\rangle
 \quad\text{under }P_- .
\end{equation}
The reply is the type \(G\) box with clear fields \((c,L_G,Q)\) and record
\[
                    d_G=(j,P_-,s_-,r_-,\sigma_G).
\]
Local \(G\) verification checks the exact request, the projection list's syntax,
the applicable root or parent predicates and the signature on \eqref{eq:grant}.
Checking the supporting table and matching \(L_G=L(H)\) are \emph{outside}
local \(G\) verification: the parties check them on the packet, not by
recursing into earlier certificates. The signature check is the proof of signing authority, with no
secret key field in the predicate. All omitted root fields have a unique empty encoding.
Both roles have the same record capacity. A receiver checks its \emph{exact} request, the cover and
the local grant proof. In particular no holder decryption or secret-dependent test on a
sender-chosen ciphertext is part of acceptance. Sender output is a read-only randomized
operation on its signing key and any input credential.

\subsubsection{Completion and storage}\label{sec:completion}

A holder with \(s,a,Q\) and an acceptable \(G\) can choose an enlarged cover \(H^+\), including
the original table as a subsequence. More generally supply a strictly increasing map \(\mu\)
witnessing that \(L_G\) is a subsequence of \(L_N=L(H^+)\). This is checked on projections.
Concatenation suffices for several pending sessions. The holder draws independent standard \(r\), computes
\[
                            D_N=E_{K_U}(s;r),
\]
and constructs the type \(N\) box on \((c,L_N,D_N)\) with record
\begin{equation}\label{eq:receipt}
                          d_N=(s,a,r,G,\mu).
\end{equation}
The predicate checks the state, the \emph{entire} local grant verification, matching profile,
\eqref{eq:allowed} on its offer, \(R=E_{K_U}(s;a)\) for its request, \(D_N=E_{K_U}(s;r)\), the
map and all lengths. The proof does not require the opening of \(G\). The recipient appends \(N\)
with references to the cover, initially in order, and publishes the row with no parent marked.
The recipient stores \(s,r\) and this row with access to its public table, erasing \(a\), the old
request, reply and local proof tapes. A holder need not store the source, offer, delivery order,
or a link to a particular session. A transport observer can retain the original requests and
replies.

An ordinary wallet is the participant's key pair, all completed holdings and public data.
Unfinished ordinary sessions, if kept across calls, include the actual pending records. No
sender-specific history of signing calls is required. The experiment keeps exact logs for
accountability. An adversary can itself keep all information it sees, including messages it made
as issuer, pending records it owns and the full inputs and openings of any malicious recipient.
Nothing relies on erasure by the adversary.

\emph{Issue} uses Section~\ref{sec:reply} at zero. \emph{Delegate} uses it at a positive index.
A malicious recipient may stop at the grant, normalize it repeatedly or process it in any other
way. Two normalizations of one grant necessarily certify the same state in the real system. This
follows already from the unique decoding of \(R\). Reuse of a right for many showings or allowed
delegations is intentional.

\section{Showing, tracing and sizes}\label{sec:presentation}

At a transfer both parties see the cover. At a showing the holder proves that the
whole table checks, but the verifier need not receive it. Only a trace follows
the particular sequence of grants.

A public request \(z\) contains the mode, schema, trust list, disclosure indices with values,
session context, a polynomial-time Boolean policy on the terminal certified state and profile,
a unary address allowance and a unary capacity \(b\) for the unsigned record. Check syntax, exact disclosures of present slots, mode and schema,
containment of the profile's trust list in the verifier's, and the policy. A singleton trust
list is permitted. The same \(z\) may admit different profiles. Only what is in \(z\) is public
at showing time.

A showing uses a verified table and a designated terminal row \(i\) with opening \(s=(P,A,e),r\) of
\(D_{N_i}\). Encode \(i\) in \(\lceil\log_2(|H|+1)\rceil\) bits.
The unsigned tuple \(\langle c,H,i,s,r\rangle\) must fit \(b\) bits.
Its signature is allocated separately by Section~\ref{sec:sizes}.
With fresh label \(F_S\) sign
\[
 m_S=\langle\text{show},z,c,H,i,s,F_S\rangle
 \quad\text{under }P.
\]
The showing is the type \(S\) box on \(z\) with size-\(b_S\) record
\begin{equation}\label{eq:show}
                         d_S=(c,H,i,s,r,\tau).
\end{equation}
The predicate performs all the checks just stated, including the entire public table check
\eqref{eq:table}, and verifies \(\tau\) on \(m_S\). Verification is local box verification.
Showing changes no wallet.

\paragraph{\texorpdfstring{T\kern.045em race and judge.}{Trace and judge.}}
The opener starts with \eqref{eq:show}. At its index \(i\) the opener reads \eqref{eq:receipt}
and opens the exact grant inside \eqref{eq:receipt}. After checking the current state against
its commitment, the opener outputs the certified state, grant and signer with the opening
evidence. The trace ends if \(j=0\). Otherwise the
next row is
\begin{equation}\label{eq:route}
                          i'=\rho_i[\mu(j)]<i.
\end{equation}
The opener checks agreement with the parent state of the grant and repeats. The judge replays these
instructions using the public local judges at every step, checks exact agreement at links and
rejects missing or surplus steps. Compare states, not equality of possibly different valid
randomizers. A trace can also be started at a verified public row or at a grant with its cover.
For a grant alone the child is identified by its committed request until its receipt is opened.

For any accepting real showing, \eqref{eq:box} supplies \eqref{eq:show}. Every visited row has a
true \eqref{eq:receipt}, which verifies a true grant. At a nonzero index the projection equality
and \eqref{eq:table} give the very commitment opened by the grant. Its state must equal the one
in the next row by genuine decoding. Equation~\eqref{eq:allowed} and the ceiling test give
attenuation, and each parent can delegate. Every step decreases the row index strictly, so the
first row possible at the end must use a trusted root. AC permits no extension. This proves
complete tracing, including for maliciously assembled packets. Every judge-accepted record is
forced by its own \(U\). Equation~\eqref{eq:route} then fixes the route even in the event of a
digest collision. Digest security is used for authentication of historical prefixes, never to
make the judge single valued. Honest completeness follows by producing the indicated witnesses
at each step and perfect completeness of the primitives in
Sections~\ref{sec:circuits} through~\ref{sec:boxes}. Nothing is consumed on use.

\subsection{Sizes and rerandomization}\label{sec:sizes}
For a fixed type with public shape, let \({\cal L}_t\) be
\eqref{eq:proof-length} on its indicated rows. Its proof length is
\(h+a+{\cal L}_t+(2h+L_H)(a+h)\), with
\(|v_F|=5+2(|\mathrm{finish}|+|t|+|x_t|+h+a+{\cal L}_t)\).
The strings \(x_t\) include \(b_t M(2+\ell)\) box bits except for \(R\).
These formulas use raw fixed arrays, including fixed-size fields of tuples
before the displayed framing. For \(d_G,d_N\) concatenate the field frames
of the displayed record tuple, then pad with zeroes to the sum of the
maximum frame lengths. For \(d_S\) use the split below.

The order of the size calculations matters: a reply must accommodate the
request, and a receipt must accommodate that reply. Write \(a_0'\) for the
unary allowance in a profile or showing request, \(O\) for the maximum
padded offer width, \(p_m=m(h+a_c M)\) for the projection bits,
\(q_R\) for the maximum request length at the profile, and \(g_m\)
for the maximum encoded grant length for covers of counts at most \(m\).
The fixed convention for the address capacities (before adding
the \(n\) pad bits) is
\[
\begin{aligned}
 D_R^{\rm addr}&=(1+a_0'+a_c+O+L_H)^2,\\
 D_G^{\rm addr}(m)&=(1+a_0'+p_m+q_R+a_c(1+\ell)+L_H)^2,\\
 D_N^{\rm addr}(m)&=(1+a_0'+p_m+g_m+a_c(1+\ell))^2,\\
 D_S^{\rm addr}&=(1+a_0'+|z|+b+L_H)^2 .
\end{aligned}
\]
These are evaluated in the displayed order. Thus a complete \(Q\) can
be an input to a grant, and a complete grant can be an input to a receipt.
A public supporting table can be fixed as common data, with the address
specifying variable fields or selecting between histories. A general
command or coherent callback must fit the announced width.

For a showing the first \(b\) bits of \(d_S\) contain the framed
unsigned tuple with checked zero padding. The second part is the
fixed-length signature. In this layout
\[
                  b_S=b+s_A(n+D_S^{\rm addr}).
\]
The signed message contains \(z\), which itself contains the unary \(b\).
The signature is sized from \(z\) and the nonce width. Neither the
signed input nor the nonce width depends on \(b_S\).

The layout uses a common padded slot width (the maximum in
the schema), with zero checks above each actual width. The offer owns the
padding: bound its policy scan by the offer width without separately
padding that field. Root and slot counts, width, address
allowance and offer bound are aggregate dimensions. The request layout
depends only on these dimensions and \(n\). For \(G\) the additional
dimension is the cover count \(m\). Its record allocates the larger
of the two role widths for each field, including a full state and
seed even for a root. The signed message uses fixed-size padded parent
fields, index \(j\) of width \(\lceil\log_2(m+1)\rceil\) (empty for
\(m=0\), necessarily zero), and a presence bit followed by the digest.
At a root set the presence bit, digest, parent state and opening slots
to zero; retain the actual root key. Otherwise set the presence bit to one.
For \(N\) a list of size \(m\) accommodates a whole grant for any
count \(0,\ldots,m\) and a map of up to \(m\) indices into that list.
The map is a raw array of \(|L_G|\) positive indices of width
\(\lceil\log_2(m+1)\rceil\), empty for an empty domain.
For \(S\) the public bound \(b\) bounds every count, table length
and inner width in the unsigned tuple. The appended signature uses
the separate bound above. Unary capacities and explicit
tables are mandatory. Padded parser scans can loop over all the above
aggregate dimensions up to \(b\), and check each individual row by
its own length in a separate scan. The number of dimensions in a
single scan is constant. The checks on individual rows are conjoined.
No Cartesian product of possible layouts of all rows is formed.
All validity checks in a nested verification use the current public
setup. The sequence of internal verifications is
\(S\to N\to G\to R\), with only a fixed authorization verification
below them. Each step has a fixed polynomial bound in its input maxima.
A grant sees only the projections of the preceding rows. Thus a new
row has size bounded by a fixed polynomial in \(n,|c|,m\), independent
of earlier proof lengths. The default table stores each public row once.

Two costs should be distinguished. The number of masked predicate
table entries is zero. For a dense public word product with \(m\ge B/4\)
terms the number of row arguments is \(O(m)\), compared with a
direct ripple addition per term using \(\Theta(mw)\) bit operations.
The finish bank occupies \(4h(a+h)\) bits in place of \(4h|v_F|\)
for literal bit selection on the whole payload. In fact the credential
array contains a path slot with at least \(hL_H\) private bits. All
are represented by columns, so \({\cal L}_t\ge hL_H M\).
Also \(|v_F|\ge2(a+{\cal L}_t)\). The saving relative to literal
selection is thus positive for every instance and grows with the
transcript when \(a\) is held fixed. These local improvements give no
general bound on the ratio of total showing sizes between versions.

For the same accepted grant and request opening, each normalization
draws a new independent \(r\) and uses fresh box and certificate coins.
In particular, for \(D=E_{K_U}(s;r)\),
\[
 D'=D+E_{K_U}(0;r'-r)=E_{K_U}(s;r'),\qquad
 \Pr[D'=z\mid s,r,G]=
 2^{-\ell a_c}\#\{r':E_{K_U}(s;r')=z\}.
\]
The signed difference need never be accepted as a standard opening.
The new receipt is made from the underlying fields. Later showings use
fresh independent banks and seeds on the stored holding. No public
procedure for rerandomizing a previously signed transcript is assumed.

\section{Information in one reversible call}\label{sec:quant}
Suppose two submissions both match entries in the same call's table.
Each might be a possible reply, yet no single address need supply the
openings for both. Marking one address as the signed message would change
the experiment. We instead track which opening coordinates can occur
together, retaining interference between addresses and across banks.

\subsection{The projection estimate}\label{sec:projection}
Fix one call and one layer of banks, either the finish layer or the
participant layer. Condition on the incoming classical data, independent
coins, public hash family and the hash of every opening of these banks.
The incoming quantum state may be entangled with a reference. It is
independent of the individual preimages conditional on these data.
The opening variables \(Z_i\) form an independent product of uniform
fibers. The index \(i\) includes the bank occurrence, position and bit.
An address \(x\) can use only coordinates in \(S_x\), determined without
any \(Z_i\) beyond their fixed hashes. Failure or idle branches can use
the empty set. In our applications this is the set of selected positions
in one selection string \eqref{eq:select}. For the finish layer fix the participant coins first.
For the participant layer fix all finish openings first. In the latter
case a finish payload may depend on selected participant preimages, which
does not enlarge their set. Neither bank's own selected bits depend on
its preimages. Computation of unselected bits followed by exact cleanup
also has this property as a map on the live registers.

\begin{lemma}[One call]\label{lem:projection}
Suppose every fiber in this layer has maximum atom at most \(\zeta\).
A subsequent classical output \(o\) prescribes a set \(D_o\) of at most
\(m_*\) coordinates and a proposed preimage for each. Except for dependence
through the call, the continuation and the reading of this output are
independent of the preimages. Then
\[
 \Pr[\ \forall x,\ D_o\not\subseteq S_x,\quad
                    \text{all prescribed guesses correct}\ ]\le m_*\zeta .
\]
This also holds with adaptive subsequent calls on independent new private
tapes, and with intermediate classical measurements.
\end{lemma}
\begin{proof}
We need the probability of the guesses and the output together, so we
retain the weight of each outcome throughout. A purification of the
continuation keeps classical outcomes in orthogonal registers. An instrument with operation matrices
\(A_j\) and \(\sum_j A_j^* A_j=I\) acts by the norm-preserving linear map
\(v\mapsto\sum_j|j\rangle A_jv\). Branch-dependent continuations act
on their respective summands. Let \(v_o(Z)\) be the final vector at
outcome \(o\), including all unused registers. Its squared norm gives
the outcome probability and \(\sum_o\mathbb E\|v_o\|^2=1\).
Immediately after the call the vector is a sum over \(x\) of functions
of \(Z_{S_x}\), by \eqref{eq:forward}. Linearity preserves this sum
property for each final vector.

In the Hilbert space of vector-valued functions with squared norm
\(\mathbb E\|v\|^2\), averaging over coordinate \(i\) is an orthogonal
projection \(P_i\). The projections commute by independence. Expanding
\(\prod_i(P_i+(I-P_i))\) gives orthogonal components indexed by the
set of centered coordinates. A component can be nonzero only if its set
is contained in some \(S_x\), since averaging a missing coordinate does
nothing. Now the first condition in the lemma matters: every surviving
component misses at least one coordinate of \(D_o\). Grouping by the first
such coordinate partitions the components. The group
\(w_i\) is independent of \(Z_i\), and the groups are orthogonal.
On the event of matching all guesses,
\(\|\sum_iw_i\|^2\le |D_o|\sum_i\|w_i\|^2\).
Each summand is bounded by retaining only the guess constraint on its
own missing coordinate. Independence bounds its integral by \(\zeta\mathbb E\|w_i\|^2\).
Summing over groups and outputs proves the bound without a count of
addresses, guesses or possible outputs.
\end{proof}

For a fresh \(L_H=2h\) bit opening with an \(h\)-bit hash, the chance
that its fiber has size below \(2^{h/2}\) is at most
\(2^h2^{h/2-2h}=2^{-h/2}\). This holds at allocation conditional on
the entire previous history and the matrices. Charge such allocations once
and take \(\zeta=2^{-h/2}\) in the lemma. A signature alleged under
a reserved name first supplies a public bank. A different list or length
gives a digest collision. For the same list a different valid preimage at
any specified position gives a compression collision with the stored one.
In the remaining case the output prescribes the actual coordinates.

For one bank, containment in a branch's set forces equality of
\emph{selection strings}, one position at a time. To turn this existential
statement into an efficient comparison, the reduction inverts the
submitted nonce with the bank's call pad. The length \(a+h\)
fixes the nonce width. Nonzero recovered padding, an inactive address
or a different bank at the recovered address rules out containment.
Otherwise it evaluates that one branch on the saved snapshot and
compares the two payloads. If their selection strings differ there is
no containment. If the strings agree and the payloads differ, the
two concrete inputs to \(H^*\) give a collision. If the payloads agree,
the submitted openings coincide exactly or one gives a compression
collision. The candidate alone and the preassigned tape suffice for
this procedure. The proof of Lemma~\ref{lem:projection} never needs
to measure the address that contributed to the final state.

For two distinct payloads in one bank, equality of selection strings
already gives a digest collision on the two submitted strings. Unequal
selection strings require both choices at some position.
Payloads in different banks of one layer require two banks in a single
branch. Neither union is contained in any \(S_x\). If the output changes
only a valid opening it already supplies a collision. These conclusions
apply also to an unused but allocated bank, whose positions are never
selected. For two candidates a duplicated coordinate with inconsistent
guesses can be discarded after the collision test.

The lemma is applied to fixed slots of the public submissions, including
nested decoded signatures and pairs of slots. The local decoders and
public checks used to read those slots do not require the tested bank
openings. The experiment can inspect every slot in a fixed bounded order.
For a fixed layer, a slot is mapped to prescribed positions by reading
the submitted list, nonce and digest. An inconsistent or inapplicable
slot can be ignored. This mapping uses the submitted bytes and setup
decoders, never a test for equality with the private openings.
The experiment may subsequently select a collision or the first
violation by a private log comparison. The upper bound sums over the earlier slot
events, without conditioning on that selection. The continuations in the
lemma do not use the tested bank again. This is why the online tests
are private, ordinary pending records contain only already selected
information, and the privacy comparison below changes the refusal rule
before any functional resampling. Classical singleton calls can leave
their whole computed reply and private update in the continuation as
functions of the very same selected set. Subsequent use of that data
is a fixed operation on these registers.

\subsection{Changing a private reply function}\label{sec:functions}
Privacy requires a different comparison. An issuer can turn a superposition
of requests into a superposition of replies before completion reads the
request function again. Fix the snapshot and shared randomness of an
operation. Suppose a fresh family of branch tapes is
accessed through at most three reversible evaluations of one deterministic
function of an address and its tape. This count includes uncomputation.
The law of the final density matrix is unchanged if the six-wise family is
replaced in the analysis by independent tapes at every address, instantiating
the \(2q\)-wise independence principle~\cite{zhandry12} at \(q=3\). Indeed
on ket and bra each evaluation is a sum of address-controlled matrix
elements, each depending on one tape value. Every entry of the density
matrix after three uses is a finite sum of terms depending on at most six
addresses. All other operations are linear maps on this matrix independent
of the table. The argument allows adaptive choices between uses and
classically recorded outcomes. The independent table is used only in
a distributional identity. In particular three calls to the same
function do not acquire fresh independent values at a repeated
address. The service may keep a private register in superposition,
because it uses this register only as an undisturbed control in
the computational basis. Tracing out the register thus gives precisely
the same mixture over complete histories as sampling once.

Now let two independent-entry reply tables have pointwise distances
at most \(\delta\), including any material needed at a repeated use.
At each address write the two laws as a common part of mass
\(1-\delta_x\) and two residuals of mass \(\delta_x\le\delta\).
Draw a base table from normalized common parts (arbitrary at mass zero)
and independent flags with probabilities \(\delta_x\). At flagged
addresses replace by the respective residuals. Each marginal is correct.
On the next query state of the purified base computation, either
replacement gate agrees with the base gate off the flagged addresses.
The norm of the difference on that state is thus bounded by twice the
norm of its projection onto the flagged addresses. Conditional on the
base computation, this projection has expected squared norm at most
\(\delta\). Telescoping with base prefixes and changed suffixes, followed
by Cauchy--Schwarz, bounds the expected vector distance by
\(2r\sqrt\delta\) per side for \(r\) evaluations. Any final event
probability differs by at most twice the vector distance, by expanding
the two quadratic forms of its effect \(0\le E\le I\).
Thus the two runs differ by at most
\begin{equation}\label{eq:channel}
                         8r\sqrt\delta .
\end{equation}
This comparison uses no access to an inverse adversary. When a family
is allocated adaptively, condition at allocation on the common classical
snapshot and the incoming quantum state. The estimate is uniform in
that state. Families may be changed one at a time for this statistical
argument. For a random setup key the bound uses
\(\mathbb E\sqrt\delta\le\sqrt{\mathbb E\delta}\) after the worst
workload counts. If auxiliary tapes are fixed in this conditioning, the
fresh family being changed must be independent of them.

\section{Online accountability reduction}\label{sec:accountability}

The same signed grant can arrive in two different packets. Before counting
the authorizations supplied by a call, we must distinguish a change of
cover from a change of ancestry.

\subsection{Why the selected chain is authenticated}\label{sec:history}

Fix a genuine setup. The correctness argument in Section~\ref{sec:presentation} determines every
selected route. Suppose a submitted extension has exactly the logged signature and message at an
honest index. Compare its input history with a logged one, using the signed \(j\) and \(L_G\).
If the selected parent objects differ, \eqref{eq:projection} gives different canonical node
strings with equal digest. Otherwise the objects and their judged records agree exactly. In
particular the internal grant, its selected index and the embedding \(\mu\) are the same. If
this is a root both histories end. Otherwise \eqref{eq:route} and \eqref{eq:table} force the
same next projection, even if the two external routing vectors differ. Since the indices
decrease, this scan either finds two different node strings with equal digest or establishes
identity of the selected histories in polynomial time. The same proof covers a grant presented with a new
supporting packet. Merely comparing parent state commitments without authenticating their
origins would not give this result.

The requester signs \(m_R\), which contains the binding commitment \(R\),
not the whole request \(Q\). The grant signer signs \(m_G\), which contains
that exact \(Q\), including its proof. Neither signature authorizes a change
of the committed state. Normalization proves the same state in \(D_N\). The next
signer needs a signature under the very key in that state. The showing similarly requires the
terminal endorsement of the whole input and a fresh proof label. Copying an issuer reply, the
public rows or even the state openings does not supply that endorsement.

\subsection{One comparison sequence}\label{sec:reduction}
All security tests generate the setup data they need locally except for
the rows explicitly reserved for their decision input. They can evaluate
an entire forward call from its polynomial description. The following
games test the actual online event, computed by the inverse nonce procedure.
In particular no coherent query is answered by first measuring its address.

In \(U_0\) the reduction generates hidden trees for all honest principal roots
and allocates a leaf for each participant reservation. Only the reduction
knows the root openings and paths. This gives the real law. In \(U_1\)
each such bank instead has a precomputed \(\phi\) using \(t_A=1\)
with its true path and zero \(X'\). Both fillings satisfy
\eqref{eq:signature-relation}. These are polynomially many classical
arrays prepared before address evaluation, so the statistical charge is the
sum of \eqref{eq:hiding} over reservations, with the key fixed first.
The same keys, bank names and actual retained \(X\)'s are available
even after any sequence of disclosures. All implicit log evaluations
use the corresponding precomputed array. No secret-dependent change to
the meaning of freshness is made.

The authorization now uses a path even for an index later disclosed.
In \(U_2\) only \(K_A\) becomes genuine; its evaluation matrices remain
uniform. In \(U_3\) the matrices also acquire the law
\eqref{eq:key-law}. Each is one decision comparison, of \(\ell\)
and \(DM\) rows respectively. In the first the algorithm never needs the
unknown decoder. In the second the commitment key is local. The test only
needs the independent \(K_D\) decoder for inspecting credential arrays.
The new-minus-old signs on wins are both positive for real minus uniform,
so the old-minus-new signs are both negative.

At \(U_3\) the reduction can generate all decoders itself for the last
comparison. What a first win implies depends on which part of the
submission lacks support.
\begin{enumerate}
\item A missing participant signature at a still unexposed index has a
bank name. If reserved there, compare its public list and signed payload
against the reconstructed branch as in Section~\ref{sec:projection}.
Containment gives either a digest collision on the two available payloads
or the exact signature in the log, since the payload includes the
authorization array and changed openings give a compression collision.
Failure of containment with correct openings is the bounded guess event. If the name has never been reserved there, read \(\phi\).
The preimage option gives a collision with the stored \(X\) or guesses
it. The path option has the classical tree comparison. Before disclosure
this \(X\) was used only through its hash in \(U_3\). A supplied secret
is tested by hashing, never by equality with \(X\).
\item A changed input history for an exact edge gives the projection
collision of Section~\ref{sec:history}. For a fresh typed pair with
a previously reserved finish name, use the first such bank. For an
identical public list reused at another type, compare against that
bank directly, even when the type changes the name. An equal list
fixes its length and therefore the nonce width, so the same inversion
works. The list,
signed payload and openings determine the whole pair. The same
containment argument gives a collision or the bounded guess event.
For a fresh honest attribution with a new finish name the participant
message includes this name. It was never signed at that index. The
request authorization is readable in the credential columns and the
other ones in the records. This reduces to the first case.
\item Two different outputs of one call use the two-slot conclusion of
Lemma~\ref{lem:projection} in that layer. In case multiple banks or
histories have identical names, take a matching occurrence for the
particular call being tested. If the same prescribed openings and
payloads agree in all fields, the two strings are identical.
\end{enumerate}
All root and unused tree guesses are estimated before first use by
the hash-fiber bound of Section~\ref{sec:collisions}. For example one
may stop on disclosure and consider each candidate position before it,
without conditioning on eventual success. No unused opening enters a
tree authorization except through its hash. In the last decision test
select one of all detected collisions, including node or digest
collisions, by fixed order, expand it to a compression collision and
apply \eqref{eq:collision-test}. The same family was used throughout,
and the decision responses have been wholly private. The three
oriented tests therefore have signs \((-,-,+)\). Bounds on every
noncomputational term are given in Section~\ref{sec:loss}.

\section{Joint privacy reduction}\label{sec:privacy}
An opening query can ask about a descendant of a challenge grant. Changing
the grant first would also change the bytes against which the game tests
such a query. We first separate the refusal decision from those bytes.
For \(i=0,1\) let \(A_i\) be the real privacy game on side \(i\).
The sequence, in left-minus-right order, is
\begin{equation}\label{eq:hybrids}
 A_0,\ D_0,\ B_0,\ E_0,\ V_0,\ V_1,\ E_1,\ B_1,\ D_1,\ A_1 .
\end{equation}
Here \(D_i\) refuses opening on a challenge box bank name,
\(B_i\) also uses auxiliary paths for challenge arrays, \(E_i\)
also opens by column decoding, and \(V_i\) also uses uniform box keys.
The symbol \(D_i\) for a game is local to this section. The changed
arrays are exactly the following.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
\textbf{Challenge} & \textbf{Proofs to change} \\
\midrule
First message & its \eqref{eq:request} \\
Blind batch & every challenge \eqref{eq:request} and every returned \eqref{eq:receipt} \\
Individual blind delivery & its \eqref{eq:request}, its \eqref{eq:receipt} on success, and all its private-result uses \\
Transfer & its grant proof \\
Showing & its showing proof \\
\bottomrule
\end{tabularx}
\end{center}

Existing challenge statements, records and signatures persist through
\(V_i\) until the statistical comparison specifically removes them.

\subsection{Refusing by name}\label{sec:names}
In \(D_i\) the game refuses every verifying box whose finish name was reserved
for a challenge \(G,N,S\) already returned, including every length slot
of that call. It marks the reservations at call completion even if some
addresses failed. Request banks are never marked. Public syntax and
verification failures are handled identically. Couple the games up
to their first different answer. Such an opening supplies a valid
box whose signed pair is absent from the protected support but whose
name is reserved. In the name-refusal game this can be detected by
offline nonce inversion and replay. More precisely, inspect the unmodified
transcript of the name-refusal game, without feeding the result of the
inspection back to the caller. The continuation in that game
uses only the reserved names, never again the private openings of a
tested finish bank. A caller may retain and process an answer as it
likes. The batch continuation reevaluates only requests, whose banks
are disjoint from these reservations. The classical interface may
keep a delivered holding as a function of its singleton answer.
Thus the projection estimate applies to each opening candidate in
the name-refusal game. On the remaining exceptional event choose one
public-list or preimage collision. By \eqref{eq:collision-bound} either
direction at this join costs one positive collision test and the
specified statistical errors. The actual game still refuses exactly
the protected pairs.

\subsection{Changing the four layouts}\label{sec:switches}
At \(D_i\) the reduction reserves paths in \(T_*\) for all marked names
and for all challenge request names at generation. Ordinary operations
need no such path. Since a path depends only on the bank name, the
reduction can prepare it before knowing the address. To reach \(B_i\)
we change the proof keys, switch the filling and restore the keys.
\begin{enumerate}
\item With genuine \(K_D\), replace the matrices of \(K_D^+\) by
uniform matrices. Then replace \(K_D\) by a uniform key. The two
tests use the derivation of \eqref{eq:key-law}, in that order, with
\(DM,\ell\) rows. Opening uses only \(v_C\). Public checks of any
previous arrays use just the current public verification algorithms.
\item Switch \(Y\) from \(E_{K_D}(0,r_*)\) to \(E_{K_D}(1,r_*)\).
The entire continuation to this point uses \(r_*\) only through \(Y\).
Thus this costs at most \(2\mathbb E\delta_{K_D}\). The new endpoint
has its actual seed.
\item In the listed arrays change \(t_D=0\) to \(t_D=1\), filling
\eqref{eq:permit} with this seed and the reserved path. All branchwise
checks for returning an answer still apply. The new inactive primary
fields are zero. Both arrays are satisfied at this step. An accepted
request on which a grant is made need only \emph{verify}. A receipt
uses the actual request opening, its selected state, the public grant
verification and the embedding. No grant signer secret or decoder is
needed. The analogous statement holds for tables in a showing. Thus
these claims hold even at the intermediate key laws, on every address
where an honest operation succeeds.
\item Restore genuine \(K_D\) with uniform matrices, then the evaluation
matrices with their offsets. Paths, coins and the switched seed remain
known to the reduction.
\end{enumerate}
For step 3, fix all other coins used to generate the statement and
the finish keys. At each address \eqref{eq:hiding} applies before
the deterministic finish operation. The fresh array tape family is
independent of those fixed data. A request can be used once to return
the reply and twice in its batch continuation, through exactly the
same function producing \(Q\). Its stored seed \(a\) for the primary
receipt equation is fixed separately here. There is no use of the
array coins outside this function. The other changed functions have
one evaluation. In particular the name guard has no equality query
on a reply table. Equation~\eqref{eq:channel} therefore applies with
\(r\le3\) at each family. For classical singleton operations one can
simply couple the arrays. Evaluating on a superposition does not require
charging by its support size. The four computational signs for
\(D_i-B_i\) on the output-one bit are \((+,+,-,-)\).

\subsection{Opening by decoding}\label{sec:joins}
To change the box keys later we need an opening procedure that does not
read either secret. In \(E_i\), after the name refusal and verification,
the credential decoder reads the array. The game checks the primary equations
and returns \(d,u\) from a successful primary filling, failing otherwise.
If the decoded choice is auxiliary the algorithm may simply fail.
At this join both box keys are genuine. Whenever the decoded choice
is primary the result agrees exactly with decoding \(C\), including
the evidence \(u\). The first difference therefore gives a decoded
valid path in \(T_*\). Its name is absent from the marked box names.

For precision, the auxiliary path here must also be separated from
the request paths. The finish name includes a fixed type prefix
\emph{inside its hash input}, i.e. the finish role in the bank-name
formula is \(\langle\mathrm{finish},t\rangle\). We use this convention
throughout. If a request reservation has the same name as this
verifying box, the two displayed bank inputs differ and yield a
digest collision. Otherwise the path is to a previously unauthorized
name. Section~\ref{sec:tree} supplies a collision or an unused opening
guess. Run the whole \(B_i\) game, with the credential decoder retained
for inspection. One positive collision test covers either direction
at this join. The comparison takes place before any change to \(K_U,K_C\).

\subsection{The middle comparison}\label{sec:middle}
The transition \(E_i\to V_i\) replaces both box keys by independent
uniform keys in one decision test using two shifted blocks of \(\ell\)
rows. Neither secret is used. All openings use the credential decoder.
Ordinary calls with supplied inputs still perform their guards. This gives
signs \(+,-\) for the two sides.

At \(V_i\) the order of removal depends on who can still read a seed.
A delivered slot may be opened on corruption; a private result can be used
again but not read out. The following changes concern only the challenge
arrays in the table. Dummy strings need not have primary openings, since
the auxiliary filling is valid independently of them.
\begin{enumerate}
\item Replace \(C\) by uniform in each challenge box. For fixed
\(d,u,U\) the pointwise charge is \(b_t(1+\ell)\delta_{K_C}\).
Its seed has no surviving use. Next replace \(U\) by uniform, with
pointwise charge \(b_t\delta_{K_U}\). The seed \(u\) no longer occurs
in \(C\) or in an active array. All other processing of these words
including the finish is common. With these replacements a challenge
record and its participant signature need no longer be computed.
\item For a matched slot retain \(D_N\) and the actual opening \(r\).
The state in slot order is common. For an individual private result,
after removing records of \emph{all} its challenge uses, the only
private test on \(r\) checks the saved opening against its exact
issued commitment. This is identically true before replacement.
Drop this test, retaining the exact public row check, both eligibility
tests and every public guard. Replace its \(D_N\) by uniform at charge
\(a_c\delta_{K_U}\). This step applies also to an individual coherent
public result for which no opening is returned.
\item Only now replace the hidden request \(R\)'s by uniform at
pointwise cost \(a_c\delta_{K_U}\). In the already changed continuation,
the private receipt record is absent. There is no use of its request
seed \(a\) except through the public \(Q\). Completion still compares
with that exact \(Q\), checks grants, and computes success at the
respective position. Pending challenge data have no other reader.
The comparison takes place at the request function, without conditioning
on the issuer's later response or success.
\end{enumerate}
For each replacement, independent fresh branch tapes for that field
are used. Conditional on other coins the exposed function is obtained
from that field by common computation, including any later repeated use
of \(Q\). In particular, at this point the continuation no longer needs to
test whether a supplied state opens the replaced request. For saved
challenge sessions this equality and the matching qualification were
true by construction before replacement. Public verification and
exact matching to the session's message remain in force. Thus
\eqref{eq:channel} applies to the pointwise costs above.
The replacement uniform strings can also be produced by the explicit
six-wise construction with the necessary bit count. A coherent batch
can compute all of its receipts in one XOR answer. Conditional on the
request functions, the changed family for any one receipt occurs just
in the deterministic reply at its full \((x,y)\) address. None of this
uses independent sampling for two calls to a saved request.

Write \(V_i^\circ\) for side \(i\) after all these replacements. It is
\(V_0^\circ\) and \(V_1^\circ\), not \(V_0\) and \(V_1\), that have identical functions of
common tapes, at every address. A request has the same clear fields,
random words, auxiliary array and finish. A malicious issuer's reply
faces the same public checks on the same position. The mask, intersection
of delivery slots and enlarged covers are common. Matched deliveries
can have identical retained secrets and public rows. An individual
undisclosed result is used only through the stated double checks
and its public row. At a grant the common input is \(c,L_G,Q\), and
at a showing it is \(z\). The private choices have disappeared.
All names in the refusal rule are sampled in common public size classes.
For ordinary calls and corruptions the retained data agree. An opening
on an unprotected name runs the same deterministic program on the
same inputs, whether or not extraction succeeds. Identical reversible
gates give identical states on arbitrary references, and identical
classical instruments give identical outcome laws and conditional states.
This proves equality of the final output laws. No induction on measured
query addresses has been used.

\section{Single-execution loss with exact constants}\label{sec:loss}

The factor for the sum is smaller than the sum of the two factors.
We combine the signed comparisons first, so that one additional test
covers the residual for both games together. All counts are upper bounds
fixed from the public clocks before any decision input arrives. Setup
has no adversary-dependent input.

\subsection{A common finite envelope}\label{sec:budgets}
Let \(P_*=\max(2\ell,DM,gL_H)\). The common integer \(T\ge2\) fixed in
Section~\ref{sec:conventions} has polynomially bounded value. It is
an upper bound, computable in deterministic polynomial time from public
clock bounds, for each of the following quantities, increased to cover
both games and all intermediate algorithms.
\begin{itemize}
\item \(P_*\), number of registered principals, calls, reserved banks,
tree leaves demanded, allocated individual preimages (including roots,
tree children and principal secrets), and the lengths of payloads and selection strings.
Count unused reservations, and all length slots, including in batches.
\item Number of candidate slots over all submissions or openings,
counting every nested object, authorization, and eligible duplicate index
separately. Include an upper bound on the number of private comparisons
to previously allocated openings in a classical tree or preimage check.
\item Per comparison sequence on one side, number of altered classical
arrays, number of changed branch families across all statistical changes,
and the largest column count or number of independent bit commitments
changed at a single address in any one family.
\end{itemize}
For example computable upper bounds on these maxima can be summed
and increased by \(P_*+2\). A fixed
polynomial clock bounds the register widths, number and sizes of calls
and number of address maps. The row formulas, loops over lengths and
stored snapshots give polynomial counts. Counting possible addresses
as allocations would be incorrect. No operation enumerates them.
For the accounting choose
\begin{equation}\label{eq:budgets}
                        C_*=4096 T^8 .
\end{equation}
All tests use one \(C_*\)-row input, ignoring extra rows where appropriate.

For clarity the statistical counts in this budget can be taken from
the following per-game ledger. Put \(J_b=10T^4\xi^4\),
\(J_t=T^2 2^{-h}\) and \(J_c=P_*\varepsilon+\eta\).
If \(w_i(G)\) denotes the output-one probability on side \(i\) of
game \(G\), the two name joins each cost one collision gap plus
\(J_b+J_c\). Each path join costs one collision gap plus \(J_t+J_c\).
For \(w_i(D)-w_i(B)\) the error beyond the four oriented gaps is
at most \(4P_*\varepsilon+2\Delta+24T_i\sqrt{T\Delta}\), where
\(T_i\) counts the changed challenge arrays. The error in the middle
beyond its two gaps is at most
\(2P_*\varepsilon+24\sum_i T'_i\sqrt{T\Delta}\) with \(T'_i\)
the number of remaining changed families. By definition
\(T_i+T'_i\le T\). The accountability residual is bounded by
\(T^2\Delta+2P_*\varepsilon+J_b+J_t+J_c\).
The gap at a separation join always upper bounds either direction
after adding the indicated errors.

Here is an explicit bound in the case \(C_*\xi\le1\), which implies
\(T\le2^p\). Put \(\zeta=2^{-h/2}\le\xi^4\).
For one application of the bank analysis the small-fiber event costs
at most \(T\zeta\). There are at most \(T\) tested banks,
\(T+T^2\) choices of one or two output slots and \(2T\) required
coordinates. Thus even summing over both layers costs at most
\(2T\zeta+4T^2(T+T^2)\zeta\le 10T^4\xi^4\) including small fibers.
A tree or preimage guess comparison costs at most \(T^2 2^{-h}\)
by the pre-use estimate. One collision test costs at most
\(P_*\varepsilon+\eta\) beyond its signed gap. Every other
computational switch costs at most \(P_*\varepsilon\).
The authorization filling change costs at most \(T^2\Delta\).
For each side of privacy the setup bit costs \(2\Delta\) and all
branch-family replacements together cost at most
\(24T\sqrt{T\Delta}\), by \eqref{eq:channel}. These bounds apply
even when a limit is attained only on a rare transcript. Arrays or
families missing at some allocation time can be treated as idle.
At most three applications of the bank analysis, three tree or
preimage analyses and five collision comparisons are needed in the sum.
Consequently an upper bound on its residual, also valid individually, is
\[
 30T^4\xi^4+3T^2 2^{-h}+17T\varepsilon+5\eta+
 (T^2+4)\Delta+48T\sqrt{T\Delta}\ \le\ C_*\xi^3 .
\]
The individual games have the following signed comparisons. A sign
reversal on a bit test means complementing its output.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lclY@{}}
\toprule
Target & Count & Signs in groups & Meaning\\
\midrule
Accountability & 3 & \((-,-,+)\) & Two authorization keys and one collision\\
Left minus right & 14 & \(\begin{aligned}[t]
 &(+),\ (+,+,-,-),\ (+),\\
 &(+,-),\\
 &(+),\ (-,-,+,+),\ (+)
\end{aligned}\) & Names, array keys, paths, box keys, paths, array keys, names\\
Sum & 17 & concatenate & Same budget\\
\bottomrule
\end{tabularx}
\end{center}
The right array group is in the same forward numbering with reversed
signs. The four singleton joins bound separation probabilities on either
side, all with positive collision tests. Swapping the side names gives
the other orientation. With \(a_0\) the comparison count and \(d_i\)
the resulting oriented decision gaps this proves, for each directed
target \(V\),
\begin{equation}\label{eq:directed}
             V\le\sum_{i=1}^{a_0} d_i+C_*\xi^3 .
\end{equation}

\subsection{Removing the additive error in \texorpdfstring{\eqref{eq:directed}}{the directed bound}}\label{sec:exact}

For explicit finite accounting we use one additional bit experiment on the \emph{same decision
law}. Its purpose is to include the very small distributional errors in a multiplicative
inequality. This step explains the choice of the additional polynomial row budget and the error
cutoff.

Consider the event that among \(C_*\) rows at least one matrix row is the all-zero vector.
Output zero if there is none. Otherwise for the first such row output the indicator that its
response has least absolute lift at most \(t\). The event depends only on the uniform matrix and
has probability \(1-(1-\xi)^{C_*}\). Conditional on that matrix, at the chosen row the real
response is precisely the error modulo \(q\), so the probability of one is at least
\(1-\varepsilon\). The uniform probability is \((2t+1)/q\le\rho\). The conditional difference is
at least \(1/2\) by \eqref{eq:margins}. Consequently the signed gap \(d_*\) satisfies
\begin{equation}\label{eq:counting}
  d_*\ge \tfrac12(1-(1-\xi)^{C_*})
  \ge \tfrac14\min(1,C_*\xi).
\end{equation}
For the last inequality, \((1-\xi)^{-C_*}\ge(1+\xi)^{C_*}\ge1+C_*\xi\) and
\(x/(1+x)\ge\min(x,1)/2\) for \(x\ge0\). Only this elementary counting identity is used. For
polynomial budgets the probability in \eqref{eq:counting} is negligible. This accounting does
not presume a numerical security level.

Let \(K=a_0+1\), respectively \(4,15,18\). If \(C_*\xi>1\), use just \eqref{eq:counting}. Then \(K
d_*\) is at least one for the individual games and at least two for the sum, which suffices.
This branch includes every \(T>2^p\). In the remaining case use \(2D\) fair bits to sample a
uniform integer in \([0,2^{2D})\). Give each of the \(a_0\) oriented tests a separate interval of
exactly \(\lfloor 2^{2D}/K\rfloor\) integers. The remaining integers select
\eqref{eq:counting}. The reduction runs \emph{only the selected test}, on one input of \(C_*\) rows. Its signed
gap \(d\) satisfies
\begin{equation}\label{eq:exact}
  \begin{aligned}
    Kd &\ge \sum_{i=1}^{a_0} d_i + d_* - K^2 \xi^2\\
    &\ge \sum_{i=1}^{a_0} d_i + C_*\xi^3\ \ge V .
  \end{aligned}
\end{equation}
Indeed each ordinary signed gap is in \([-1,1]\) and loses less than \(K2^{-2D}\) from rounding
its scaled weight. The last weight is at least \(1/K\) and \(d_*\ge0\). For the second line use
\(K\le18,\ C_*\ge1,\ D\ge160\), giving \(324\xi+\xi^2<1/4\). Thus \(K^2\xi^2+C_*\xi^3\le
C_*\xi/4\). This proves \eqref{eq:exact} with \emph{no residual term} and exact bounded-time
sampling. The larger \(C_*\) affects sample count and running time.

The maximum of the two separately proved directed privacy bounds controls
the absolute gap. The same argument applies to the two sum tests. This is a
per-parameter comparison of probabilities; no test estimates or selects a sign.
In the directed guessing convention \(2\Pr[\text{correct}]-1\) use the corresponding single
direction. For the sum, a selected test runs at most one of the two adversaries. In all cases
the constants in Section~\ref{sec:theorem} are independent of every budget, the circuit, the
depth and \(n\).

\section{Scope and provenance}\label{sec:scope}

With common public inputs, the recipient can learn the candidate keys and still
face a hidden choice \emph{within a public cover}. Matched deliveries hide the
request-to-wallet link. The table is public traffic but need not reach the showing
verifier. The issuer can test unknown inputs; the recipient can privately select
a subset of the delegator's public ceiling. Profiles and ceilings must be acceptable
leakage. A singleton trust list identifies its member.

Each link certifies attenuation and public trust. Policies allow issuer predicates,
selective disclosure and arbitrary terminal-state predicates. A new circuit on raw
history could ask for an ancestor's identity and is outside the language. Our games
specify cover traffic, atomic blind delivery and opening exclusions rather than
presume equivalence to other CL or BLNS definitions.

\paragraph{Why the opening restriction matters.}
With distinct candidate keys a recipient could normalize the challenge grant,
make an ordinary showing and identify the signer from its complete trace.
Excluding challenge showings alone would miss this case. Actual tracing is
complete; privacy queries stop at the protected object. In showing-only comparisons
every nonchallenge showing remains fully traceable.

\paragraph{Query boundary.}
Fresh forward XOR gates accept arbitrary targets. Privacy relies on the
masked address, nonce and digest selections and joint law of the branch
coins; substituting one unmodified seed on every branch need not work.
The caller gets neither repeated inverse access to a fixed wallet unitary
nor a clean amplitude encoding of the reply law. Corruptions, persistent
writes and tracing are classical. Corruption does not recover erased call
tapes. Counting concerns distinct signed results, not wrappers of the same bytes.

\paragraph{Provenance.}
The Zenodo concept record \bibdoi{10.5281/zenodo.25903093} groups
the earlier releases of January~2, 2027. The initial version~1.0.0~\cite{pw27dac10}
constructed adaptive-corruption delegatable anonymous credentials from plain LWE
in which recipients received explicit delegation chains.
Version~1.1.0~\cite{pw27dac11} introduced blind issuance with matched delivery and
hidden-chain private delegation over flat public covers. At modulus
\(q=\widetilde{O}(n^5)\) it used classical protocol queries and an internal general
circuit proof, with advantage multipliers \((4,17,20)\). Here digit equations,
two local tests, direct path slots and nonce-indexed banks replace the masked
truth tables. No external general-purpose NP-NIZK compiler is needed. The larger
modulus \(q=2^{8k+32}=\Theta(n^8)\) is independent of depth. Issuance, delegation
and showing now admit coherent quantum queries on fresh private tapes, including
coherent blind callbacks. The single-execution multipliers are \((4,15,18)\)
with zero final additive error. Companion preprints
provide methodological context without serving as black-box assumptions: private
trees and adaptive disclosure in~\cite{pw27sig}, residual-based public challenges
in~\cite{pw27qcca}, fresh-tape superposition signing in~\cite{pw27qsig}, and
concurrent blind signature comparisons in~\cite{pw27blind}. All reductions for
Theorem~\ref{thm:credentials} are self-contained in
Sections~\ref{sec:parameters} through~\ref{sec:loss}. The comparisons are selective;
no result from a recent preprint is a premise of the proof.

\paragraph{Reproduction.}
The command \texttt{python3 -I -B -W error verify.py} runs smoke checks and
small comparisons, including a serialized five-row route. These checks neither
prove the theorem nor certify the decision assumption.

The distinction between the cover and the route persists after delivery.
A recipient can publish a receipt and later delegate from it. The next holder
can check every reference in the cover and still need not learn which one
the grant selected. Recovering that route is the opener's task.

\pdfbookmark[1]{Author contributions and use of AI}{contributions}
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic
framework and proof strategy, reviewed and revised the manuscript, and take
responsibility for the content of the paper. AI tools (Antigravity and Codex)
assisted with proof exploration, verification scripting, and manuscript
preparation.

\pdfbookmark[1]{References}{refs}

\end{document}